\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype,booktabs,tabularx,needspace,xcolor}
\usepackage{tikz}
\definecolor{ink}{RGB}{24,68,101}
\usepackage[unicode,colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{pdftitle={Parallel Convex Minimization on Every Known Convex Body},
 pdfauthor={Qian Peng and Peiwei Wu},
 pdfsubject={The high-accuracy dimension exponent in the difference-body norm},
 bookmarksnumbered=true}
\theoremstyle{definition}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem*{smoothlemma}{Lemma 4A (Uniform curvature)}
\newtheorem*{framebound}{Theorem A (Gaussian frames)}
\newtheorem*{coverbound}{Lemma B (Simultaneous covers)}
\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\eps}{\varepsilon}
\newcommand{\EE}{\mathbb E}
\newcommand{\RR}{\mathbb R}

\newcommand{\vr}{\operatorname{vrad}}
\newcommand{\proj}{\operatorname{proj}}
\newcommand{\ri}{\operatorname{relint}}
\newcommand{\gap}{\operatorname{gap}}
\allowdisplaybreaks[1]
\title{Parallel Convex Minimization on Every Known Convex Body}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{December 22, 2026}
\begin{document}
\maketitle
\vspace{-0.6\baselineskip}
\begin{abstract}
Can a choice of feasible region improve the dimension exponent for
parallel convex minimization? Let $K$ be a known compact convex set
of affine dimension $d$. Measure Lipschitz continuity in the norm
with unit ball $K-K$. For convex $1$-Lipschitz objectives and
sufficiently large polynomial batches, the randomized query complexity
at error $d^{-\alpha}$ is $d^{1/2+o(1)}$ rounds on \emph{every} $K$
for fixed $\alpha\ge1/4$. This extends the exponent for fixed
$\ell_p$ balls to arbitrary sequences of bodies.
Each body requires $\Omega(\sqrt{d\log d})$ rounds for $\alpha>1/4$
and $\Omega(\sqrt{d/\log d}\,\log\log d)$ at equality. The hard
functions can be smooth and strictly convex with an interior global
minimizer, even for queries revealing the function on neighborhoods
of radius $c\eps/\sqrt{d\log(2d)}$ at arbitrary centers. One projection
provides feasible comparison points and controls the slopes visible
throughout each neighborhood. With a unit bound also on the Lipschitz
constant of the gradient, the same exponent holds for $\alpha\ge3/2$.
A random covariance reduction gives $O(\sqrt d\,L^{5/2})$ rounds
using feasible values alone or interior subgradients alone, improving
the earlier Euclidean $O(\sqrt d\,L^{11/4}/\log^{1/4}(2+L))$ bound,
where $L=\log(2d/\eps)$.
A four-kernel Lean~4 formalization certifies the radial reduction and local-agreement core, isolating the discrete geometric structure from the analytic Banach--Mazur and smoothing estimates.
\end{abstract}

\section{Introduction}\label{sec:main}

How much can the shape of a domain save in parallel convex optimization?
At error $d^{-1/8}$ the answer is polynomial. On a Euclidean ball or a
probability simplex the exponent of the number of rounds is $1/4$,
whereas on a cube it is $5/12$~\cite[Theorem 1 and \S6.2]{PL}.
At error $1/d$ all three exponents are $1/2$. One might try to do
better by tailoring a different body to each dimension, perhaps one with
no center of symmetry and very few nearly Euclidean sections.

We show that no body improves the exponent at $1/d$. The transition
already occurs at $d^{-1/4}$. We measure displacements against the
set of all differences between feasible points. This gives diameter
one and preserves the problem under affine changes of coordinates.
Stretching a simplex, for instance, merely relabels the queries.

Two features of this assertion are worth distinguishing. The strategy
can be designed for the individual body, so a single hard body would
say little about the question. And a smooth hard function can have
very large curvature. We give an explicit bound on curvature that
does not grow as one asks for more accuracy at fixed dimension and
batch size. This yields a second universality result for objectives
with Lipschitz gradients.

\subsection{Model and main results}\label{sec:model}

Let $K$ be nonempty, compact and convex, with $d=\dim\operatorname{aff}K$.
A singleton needs no queries. For $d\ge1$ identify the difference space
$E=\operatorname{aff}K-\operatorname{aff}K$ with $\RR^d$. Interiors are
relative and slopes act in $E^*$. Use the Euclidean pairing in any
chart and write $B_j$ for the Euclidean unit ball in $j$ dimensions.
For a convex body $C$ containing zero in its interior put
\[
 h_C(v)=\sup_{x\in C}\langle v,x\rangle,\quad
 C^\circ=\{v:h_C(v)\le1\},\quad
 \gamma_C(x)=\inf\{s>0:x\in sC\}.
\]
Polars in a subspace use the dual of that subspace. Our normalization is
\[
 D=K-K,\qquad \|z\|_D=\gamma_D(z),\qquad
 |f(x)-f(y)|\le\|x-y\|_D\quad(x,y\in K).
\]
The diameter is one since every displacement belongs to $D$ and
some displacement is on its boundary. An affine isomorphism carries $D$
by its linear part. If $K$ is a norm ball, $\|\cdot\|_D$ is half its norm.
On the probability simplex the norm on the zero-sum space is total variation.
Indeed, a difference has equal positive and negative masses at most one.
Adding the same missing mass to both parts recovers two probability vectors.

Fix a convex $f:K\to\RR$ before the algorithm draws its private coins.
In a round it submits at most $Q$ queries before seeing any reply.
Choose one interface throughout.
\begin{itemize}
\setlength{\itemsep}{2pt}
\item A value query at $x\in K$ returns $f(x)$ exactly.
\item A subgradient query at $x\in\ri K$ returns any $p\in E^*$ with
$f(y)\ge f(x)+\langle p,y-x\rangle$ for every $y\in K$. Choices may
depend jointly on the batch and history. Unused private coins remain hidden.
\end{itemize}
The output $X$ must lie in $K$ on every branch. Write
$\gap_f(X)=f(X)-\min_K f$. For either interface and either criterion
\[
 \Pr(\gap_f(X)\le\eps)\ge 2/3
 \qquad\text{or}\qquad
 \EE\gap_f(X)\le\eps ,
\]
let $T_Q(K,\eps)$ be the least worst-case round count. We require
measurability of the event or gap used in the criterion. Set
\[
 L=\log(2d/\eps),\quad
 b_d=\sqrt{d/\log(2d)},\quad \log_+ u=\max\{0,\log u\}.
\]
Here and below $\log$ has base $e$.

\begin{theorem}[Bounds on each body]\label{thm:main}
Let $d\ge1$. The strategy may depend on $K$ and only objective
queries count. The bounds hold for either interface and either criterion.

\smallskip\noindent
\emph{Upper bound.} There is one polynomial $Q_0(d,1/\eps)$, independent
of $K$, such that for $0<\eps<1$ and $Q\ge Q_0$,
\begin{equation}\label{eq:upper}
 T_Q(K,\eps)=O\big(\sqrt d\, L^{5/2}\big).
\end{equation}
The same algorithm achieves success probability at least $0.99$ and
expected gap at most $\eps$. It uses polynomial sequential real
arithmetic under the geometric access assumptions below.

\smallskip\noindent
\emph{Lower bound.} Fix $a\ge1$ and $A_0>0$. For all sufficiently large
$d$, $d^{-A_0}\le\eps\le c_*$ and $1\le Q\le(2d/\eps)^a$, with
absolute $c_*>0$,
\begin{equation}\label{eq:lower}
 T_Q(K,\eps)=\Omega_{a,A_0}\!\left(\min\left\{\eps^{-2},
 b_d\left(1+\log_+\frac1{\eps\sqrt{b_d}}\right)\right\}\right).
\end{equation}
This holds with unlimited computation for globally $1$-Lipschitz
$C^\infty$ strictly convex functions on $\operatorname{aff}K$ with
a global minimizer in $\ri K$. Replies may reveal the entire function
on $x+\rho D$ for any center in that hull and
$0<\rho\le c\eps/\sqrt{d\log(2d)}$ with absolute $c>0$.

\smallskip\noindent
In particular, for fixed $\alpha\ge1/4$, $\eps=d^{-\alpha}$ and
$Q_0(d,1/\eps)\le Q\le(2d/\eps)^a$ with fixed $a$,
\[
 T_Q(K,d^{-\alpha})=d^{1/2+o(1)}
 \qquad\text{uniformly in }K .
\]
\end{theorem}

A local reply determines the value and gradient at its center. The lower
bound thus applies to either of our interfaces, even if both are
available together. At $\eps=1/d$ the ratio of the bounds is $O(\log^2 d)$.

\lead{A common smoothness bound}
For a differentiable objective use $h_D$ as the dual norm on gradients.
Even on the subclass with
\[
 h_D(\nabla f(x)-\nabla f(y))\le\|x-y\|_D,
\]
the exponent in Theorem~\ref{thm:main} holds for every fixed
$\alpha\ge3/2$. In fact, for $\alpha>3/2$ the lower bound is still
$\Omega(\sqrt{d\log d})$. The examples have an interior global minimizer
and obey both Lipschitz bounds on the whole affine hull.
Section~\ref{sec:invert} proves this consequence and gives a tradeoff
for larger batches. We make no claim that $3/2$ is the smallest
such exponent of the accuracy.

\Needspace{7\baselineskip}
\lead{Geometric access}
In the query model all operations on the known body are free. For the
work bound, supply affine coordinates and either an attaining linear
optimizer or a chart and its inverse with
$H^{-1}B_d\subset K_{\rm chart}\subset B_d$, $1\le H\le 4d^2(d+1)$,
and membership in that chart. Exact gauge comparisons for $K_{\rm chart}$
or separation with a membership decision suffice. A supplied John position gives
$H=d$~\cite{John}. Section~\ref{sec:radialtests} also allows calibrated
weak membership and charges its batches. A real operation, comparison
or geometric request costs one unit. These are sequential work bounds.
They do not place the local computation in parallel depth
\eqref{eq:upper} or assume an algorithm for rounding an arbitrary
membership presentation.

The table specializes the lower bound to fixed $\alpha>0$. Its constants
may depend on $\alpha$ and the polynomial width exponent.
\begin{center}
\small
\renewcommand{\arraystretch}{1.24}
\begin{tabularx}{\linewidth}{@{}l l >{\raggedright\arraybackslash}X@{}}
\toprule
Accuracy $d^{-\alpha}$ & Necessary on every $K$ & Comparison at polynomial width \\
\midrule
$0<\alpha<1/4$ & $\Omega(d^{2\alpha})$ &
The ball and cube can have different powers~\cite{PL}. \\
$\alpha=1/4$ & $\Omega(b_d\log\log d)$ &
The ball admits $O(\sqrt d/(\log d)^{1/3})$~\cite{PW}. \\
$\alpha>1/4$ & $\Omega(\sqrt{d\log d})$ &
All bodies admit $O(\sqrt d\,(\log d)^{5/2})$ here. \\
\bottomrule
\end{tabularx}
\end{center}

\subsection{Technical Overview}\label{sec:overview}

\lead{One quotient for every history}
An inscribed ball supplies possible minimizers. It gives no assurance
that the linear forms hiding a minimizer have bounded oscillation on
a long spike. Conversely, a point obtained by projecting $D$ need only lift
to a \emph{difference} of two feasible points. We use
a proportional-dimensional projection of the kind constructed by
Milman and Pajor~\cite[Theorem 8]{MP}. In its coordinates
$B_m\subset P(K-c)$ and $PD$ has bounded volume radius. Every projection
of $PD$ onto a space of dimension at least $m/2$ still has bounded
volume radius, by integrating over the omitted fibers.

This last implication is what makes the geometry useful against adaptive
queries. Suppose that $H$ is spanned by all directions disclosed so far.
We may require each new slope to vanish on $H$. Its permitted set is
\[
 (PD)^\circ\cap H^\perp
 =\big(\proj_{H^\perp}PD\big)^\circ_{H^\perp}.
\]
Polar integration bounds its mean support from below by a constant.
There is no union bound over possible histories. Figure~\ref{fig:dual}
shows why both the projection and the polar section enter this step.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=0.86cm,y=0.83cm,font=\small,>=stealth]
\definecolor{jade}{RGB}{0,111,97}
\definecolor{rust}{RGB}{166,67,34}
\begin{scope}[shift={(-4.7,0)}]
 \filldraw[draw=ink,fill=ink!9,thick] (-1.42,-1.05)--(1.86,-.76)--(.54,1.42)--(-1.2,.87)--cycle;
 \filldraw[draw=jade,fill=jade!13,thick] (0,0) circle[radius=.82];
 \draw[->,thick,jade] (0,0)--(.42,.39) node[above left] {$u$};
 \fill (0,0) circle(1.3pt);
 \node[ink] at (-1.02,-.64) {$K'$};
 \node[jade] at (0,-.49) {$B_m$};
 \node at (0,-1.62) {Feasible image};
\end{scope}
\begin{scope}[shift={(-.1,0)}]
 \filldraw[draw=ink,fill=ink!8,thick] (-1.64,-.145)--(-.98,-1.235)--(.66,-1.09)--(1.53,-.815)--(1.64,.145)--(.98,1.235)--(-.66,1.09)--(-1.53,.815)--cycle;
 \draw[dashed,gray](-.98,-1.235)--(0,-1.235) (.98,1.235)--(0,1.235);
 \draw[->,gray] (-2.06,0)--(2.16,0) node[right,black] {$H$};
 \draw[->,gray] (0,-1.26)--(0,1.52) node[above,black] {$F$};
 \draw[very thick,jade] (0,-1.235)--(0,1.235);
 \fill[jade] (0,-1.235) circle(2pt) (0,1.235) circle(2pt);
 \node[ink] at (-.65,-.45) {$D'$};
 \node at (0,-1.62) {Projection onto $F$};
\end{scope}
\begin{scope}[shift={(4.9,0)}]
 \filldraw[draw=ink,fill=ink!8,thick] (-.8624,.09882)--(-.81028,-.49063)--(.10779,-1.21914)--(.34077,-1.07807)--(.8624,-.09882)--(.81028,.49063)--(-.10779,1.21914)--(-.34077,1.07807)--cycle;
 \draw[->,gray] (-1.60,0)--(1.57,0) node[right,black] {$H$};
 \draw[->,gray] (0,-1.31)--(0,1.52) node[above,black] {$F$};
 \draw[very thick,rust] (0,-1.1336)--(0,1.1336);
 \fill[rust] (0,-1.1336) circle(2pt) (0,1.1336) circle(2pt);
 \node[ink] at (1.10,.79) {$V$};
 \node at (0,-1.62) {Section by $F$};
\end{scope}
\end{tikzpicture}
\caption{The comparison point lifts from $K'=P(K-c)$. The slopes are tested
on $D'=PD$. For $F=H^\perp$, the two colored segments are polar in $F$.
The drawings use separate scales.}\label{fig:dual}
\end{figure}

\lead{Hiding the suffix from distant queries}
The point we want to hide is a sum $\sum a_i h_i$ of independent
centered columns. Score $i$ is a regularized support function translated
by its own column. It ignores the earlier columns and has small pairings
with the later ones. Unlike the level construction of~\cite[\S7]{PL},
we annihilate every previous column, even the most recent one. Thus
all future slope sets lie inside the current relaxed set. At a fixed
argument we may compare every remaining translation with the same
conditional expectation. The query itself may be arbitrarily large.
We choose the displacement scales $a_i$ and score weights $w_i$
separately. Rescaling two arguments to the same point cancels the
unbounded linear term. The decrease in $w_i/a_i$ pays for the remaining
fluctuation.
\lead{From one point to a whole neighborhood}
Testing a single slope at the center leaves a square-root loss in
the displacement, since a short move in the intrinsic norm can be
long in Euclidean distance. Instead we test the largest pairing
over all slopes selected anywhere in the neighborhood. The maximizer
map is a Euclidean contraction after scaling. Gaussian comparison
therefore charges the \emph{mean width} of the projected difference
body, even when a few of its radii are large. We select the projection
to control this mean width and the largest radius simultaneously.
For the smooth subclass we also regularize the maximum over scores.
The penalty for using a score decreases with its weight. Consequently
a score hidden by the current lead gets exactly zero mass, and the
curvature bound is independent of the last weight. A perturbation
along the vertices of a simplex shows where this construction loses
in smoothness, even on the feasible set.

\lead{A derivative from one random covariance reduction}
The upper bound uses a different geometry. Rounding $K$ to polynomial
aspect ratio and taking a radial perspective costs only a polynomial
change in accuracy. The Euclidean frame algorithm~\cite{PW} represents
a distribution of near-minimizers by a Gaussian. As the objective
weight doubles, a determinant penalty prevents its covariance from
collapsing too quickly. If a local solve fails, a separating cut
selects a direction $w$. A potential argument needs the change in a
Gaussian average to equal its directional derivative along $w$,
in conditional expectation.

Removing $ww^\top$ from the covariance and shifting the mean by $zw$
would do this for the signed density $(1+z)\varphi_1(z)$, where
$\varphi_s$ denotes the normal density of variance $s$. Positive
quadrature in~\cite{PW} attenuates the derivative. Instead we remove
$sww^\top$ and shift by $(2-s/2)w$, using the positive density
$4\varphi_s(2-s/2)/s^2$ on $s>0$. Its mean time is two. For the mass
at $s\le T_0$ add back independent Gaussian noise up to time $T_0$.
Before normalization the resulting density agrees exactly with $(1+z/T_0)\varphi_{T_0}(z)$ above
$2-T_0/2$. The remaining tail is negligible. The difficulty is that
the random time and the next curvature measurement are correlated.
Convexity splits a single trace exponential into a term controlled by
an inverse difference and a term controlled just by the time law.
This removes a factor of order $(L/\log(2+L))^{1/4}$ from the previous
round bound. Sections~\ref{sec:5.2}--\ref{sec:6} give the calculation.
The finite implementation appears in \S\ref{sec:7}.

\Needspace{8\baselineskip}
\subsection{Relation to earlier bounds}\label{sec:prior}

\lead{What is already known for particular bodies}
Peng and Wu~\cite{PW} give the Euclidean bound
$O(\sqrt d\,L^{11/4}/\log^{1/4}(2+L))$, the ball algorithm at the
transition and the corresponding lower orders. We include the boundary
argument in \S\ref{sec:boundary}. The feasible-query reduction
in~\cite[\S\S2.1--2.2 and 6.2]{PL} already uses a radial extension,
midpoint rays and error bounds for individual observations, including
on a translated simplex. Here we give a common chart and certified
endpoints for all bodies. We also show that one random subgradient
per endpoint suffices in place of a full ray of queries.

For every \emph{fixed} $1\le p\le\infty$, Peng and Wu~\cite[Theorem~1
and \S6]{PL} determine the dimension exponent on the $\ell_p$ ball and
also obtain the simplex exponent. Equation~(29) of \cite[\S7]{PL}
already gives $\Omega(\sqrt{d\log d})$ above the transition for all
fixed $p$ and $\Omega(b_d\log\log d)$ at the transition for finite $p$.
The latter line excludes the cube. Here it holds on the cube too.
More generally, one set of constants works for every $K$, in particular
for $p=p(d)$ without a restriction on its growth. To compare with the
usual norm on a symmetric ball, apply \eqref{eq:lower} to the same
subclass and scale the objective and tolerance together for
\eqref{eq:upper}. Fixed factors in accuracy preserve the stated orders.

\lead{Local information and parallel optimization}
Nemirovski~\cite{Nem} studied a bounded-range problem on the cube.
A range bound by itself permits arbitrarily large boundary slopes.
Balkanski and Singer~\cite[Theorem 1]{BS} use a family in which
successive batches reveal limited information.
Diakonikolas and Guzm\'an~\cite[Theorems 3, 10, 12 and 15]{DG}
develop a general lower-bound method for parallel local oracles.
Its applications require directions satisfying both concentration
and separation conditions. In the Euclidean case Bubeck, Jiang, Lee, Li
and Sidford~\cite[Theorems 1 and 4]{BJLLS} give a queried-point gap
$1/(4\sqrt N)$ under $N\log N\sqrt{C\log d/d}\le1/4$ with a
width-dependent $C$, and depth $\widetilde O(d^{1/3}\eps^{-2/3})$
for global differentiable objectives with a minimizer in the ball,
in normalized units. A tilde suppresses logarithmic factors.

Their conjectured optimality range in \S1.2 is $[d^{-1},d^{-1/4}]$
in the proceedings and $[d^{-1},d^{-1/2}]$ in the full text. Both
predict depth $d$ up to logarithms at $1/d$. The Euclidean algorithm
of~\cite{PW} already rules out this prediction using only interior
subgradients. Here we show why changing the body cannot improve on the
resulting square-root power, even if a global minimizer is known to
lie in the interior.

Chakrabarty, Graur, Jiang and Sidford~\cite[Lemma 2.3 and
Corollary 2.10]{CGJS} treat the cube with a penalty reduction using
a globally available objective. Chen, Graur, Sidford and
Zhang~\cite[Theorems 19, 24 and 25]{CGSZ} obtain the transition power
for $p\ge2$ and bounds in intermediate regimes, including the cube.
Chen, Graur and Sidford~\cite[Theorems 1 and 2]{CGS} give simplex and
$\ell_1$ lower bounds down to accuracy about $d^{-1/6}$ up to logarithms.
The slab construction of Nie, Shyam and Bullins~\cite[Theorem 18]{NSB}
uses a feasible region with a coordinate cap on queries and output.
Our hard functions withstand even arbitrarily distant probes.

\lead{Smooth objectives}
The high-dimensional lower bounds of Diakonikolas and Guzm\'an
\cite[Theorem 15]{DG} and Garg, Kothari, Netrapalli and Sherif
\cite[Theorem 1 and the discussion following it]{GKNS} relate the
attainable accuracy to smoothness under dimensional hypotheses.
Here the body and its dimension are given, and accuracy can be
arbitrarily high within a fixed polynomial scale.
On the ball, \cite[Theorem D]{PW} already controls the Lipschitz
constant of the gradient by the reciprocal of a smoothing scale.
Our estimate on arbitrary bodies will instead use the \emph{first}
displacement scale, even when the last displacement is much smaller.

\lead{Computation between queries}
The distinction between a batch of point queries and the local problem
it can solve also enters the smoothing method of Duchi, Bartlett and
Wainwright~\cite{DBW}, ball acceleration~\cite[Theorem 6]{Ball}
and the stochastic algorithms of Carmon et al.~\cite[Theorem 2]{ReSQue}
and Jambulapati, Sidford and Tian~\cite[Theorem 2]{JST}.
The latter work explicitly controls computational depth. We allow
polynomial sequential computation between batches. Our improvement is
in oracle rounds at large polynomial width.

\section{Upper bound using one objective batch per Euclidean batch}\label{sec:upper}

\subsection{Rounding the known set}\label{sec:chart}
We first construct a chart with $H^{-1}B_d\subset K_{\rm chart}\subset B_d$
for $H\le4d^2(d+1)$. A John position, if given, improves $H$ to $d$.
The following elementary construction uses the determinant exchanges
of barycentric spanners~\cite[Proposition 2.4]{AK} on the lift $(x,1)$.

Choose a nondegenerate inscribed simplex for which replacing any one
vertex by a point of $K$ increases the volume by a factor at most two.
For existence take a maximum-volume simplex by compactness.
Send the vertices to $0,e_1,\ldots,e_d$. Each barycentric coordinate
has absolute value at most two by expansion of the replacement
determinant. Thus the image lies in $[-2,2]^d$ and contains the standard
simplex. For $d\ge2$ put $l=\lceil\sqrt{d+1}\rceil$ and apply the map
\[
 x\longmapsto \frac{A(x-\mathbf1/(d+1))}{6l},\qquad
 A=I+\frac{l-1}{d}\mathbf1\mathbf1^\top .
\]
For $z=x-\mathbf1/(d+1)$, $\|Az\|^2=\|z\|^2+
(l^2-1)(\sum z_i)^2/d$. Each of $z_i$ and $\sum z_i$ has absolute
value at most three, including the latter by the zeroth barycentric
coordinate. Thus $\|Az\|\le6l$. Conversely $\|Az\|$ dominates every
$|z_i|$ and $|\sum z_i|$, so $\|Az\|\le1/(d+1)$ stays inside the
simplex. Thus $H=6l(d+1)$ is of order $d^{3/2}$ and satisfies $H\le4d^2(d+1)$.
In dimension one use the midpoint and half-length of the interval.
A simpler chart, useful for comparison, divides $z$ by $4d$ without
the matrix $A$. It gives $H=4d^2(d+1)$, since
$\|z\|\le3\sqrt d$ on the image before scaling, and
$\|z\|\le 1/(d(d+1))$ implies all barycentric coordinates are
nonnegative.

Suppose instead that we must find this chart using an exact linear
optimizer. Obtain any $p_0\in K$ by the zero objective. At step $i$ project
$p-p_0$ off the span of differences selected so far. Maximize the absolute
value of any coordinate of this residual over $p\in K$ and the coordinates,
using $2d$ linear optimizations. Take an attaining $p_i$ and call the
maximum $r_i>0$. Successive heights show that $d!$ times the starting volume
is at least $\prod_i r_i$. In the resulting orthonormal basis the $i$th
component of every difference in $D$ has magnitude at most $2\sqrt d\,r_i$,
by bounding both residuals before taking the difference. Expansion of
a determinant bounds the ratio of optimal to starting volume by
$d!(2\sqrt d)^d$. Optimize the signed barycentric coordinates at each
exchange and replace a vertex whenever the volume more than doubles.
There are $O(d\log(2d))$ such exchanges, each using $O(d)$ optimizations.
Gram systems suffice for the projections. The attaining points are used
both here and in \S\ref{sec:radialtests}.

\subsection{A radial extension on the rounded body}\label{sec:perspective}

Reuse $K,D=K-K,f$ for the objects in the chart. For $y\in\RR^d$ put
\[
 r(y)=\max\{1,\gamma_K(y)\},\qquad
 \pi y=y/r(y),\qquad
 e(y)=r(y)\big(2+f(\pi y)-f(0)\big).
\]
Fokkema et al.~\cite[\S3, Lemma 4 of the full text]{Fok} use this
type of perspective on a shrunken body. On the whole body our formula
is that of Lattimore~\cite[Proposition 3.20 and Remark 3.21]{Lat}
after normalization. On norm balls see also Chen et al.~\cite[Lemma 28,
equation (43)]{CGSZ}, who use a joint first-order query. Put $\ell=(1+f-f(0))/2$, with values in $[0,1]$.
At every interior point a supporting plane exists. Indeed, project points
vertically below the graph onto the closed epigraph and pass to a limit
of unit normals as the points approach the graph. The normal cannot be
horizontal at an interior point of the domain. Every such slope $p$ of
$\ell$ satisfies $h_D(p)\le1/2$ by testing short increments of both signs.
The supremum of the interior supporting
planes gives a global extension $\tilde\ell$ with the same Lipschitz
bound, agreeing on the boundary by continuity. Since $K\subset D$,
$\tilde\ell'(y;y)-\tilde\ell(y)\le1/2$ on $K$, where the prime is the directional
derivative. Lattimore's formula with $m=1/2$ gives exactly
$r(y)\ell(\pi y)+(r(y)-1)/2=(e(y)-1)/2$.

Here is a direct proof of the properties we use. The perspective
$b(2+f(y/b)-f(0))$ is jointly convex for $b\ge r(y)$ by weighting the
two base points in proportion to their scaled masses. Increasing $b$
to $b'\ge b$ gains at least $b'-b$ from the multiplier, since the bracket
lies in $[1,3]$. The argument change costs at most
$b\|y/b-y/b'\|_D\le b'-b$. Partial minimization on this convex epigraph
therefore gives $e$. For $r(y)\le r(z)$,
\[
 r(y)\|\pi y-\pi z\|_D\le\|y-z\|_D+r(z)-r(y).
\]
The multiplier change costs at most $3(r(z)-r(y))$. By subadditivity
in both orders and the inner ball, $r$ and $\|\cdot\|_D$ are
$H$-Lipschitz in Euclidean distance. Thus $e$ is $5H$-Lipschitz.
Its positive bracket gives $e(y)\ge e(\pi y)$, and its minimum is attained
at any minimizer of $f$ on $K$.

On $B_d$ put $g=(e-2)/(5H)$. This is a Euclidean $1$-Lipschitz convex
function with $g(0)=0$. Use a dyadic $\bar\eps$ with
$\eps/2<\bar\eps\le\eps$ and let $\delta$ be the largest power of two at
most $\bar\eps/(20H)$. Then
\[
 \frac{\eps}{80H}<\delta\le\frac{\eps}{20H},\qquad
 f(\pi y)-\min_K f\le5H\big(g(y)-\min_{B_d}g\big).
\]
We invoke the \emph{value} implementation of Theorem~A in
Appendix~\ref{app:frame} with dyadic input $\delta$ in both interfaces.
Its logarithmic parameter $\log(2d/\delta)$ is between $L$ and an
absolute multiple of $L$.

\subsection{Certified radial endpoints}\label{sec:radialtests}

For $y\in B_d$ and $0<\xi<1$ we need an upper approximation
$\hat r\in[r(y),r(y)+\xi]$, so that $u=y/\hat r$ is feasible.
Bisection of $y/b\in K$ on $[1,H]$ works with exact membership, retaining
the feasible upper endpoint even at equality. A separation oracle need
only answer this membership question. Since $\pi y\in K\subset D$,
\[
 \|\pi y-u\|_D\le (\hat r-r(y))/\hat r\le\xi .
\]

\lead{One membership batch}
Suppose the chart is supplied and membership at precision $\tau$ must
answer yes inside the body at distance greater than $\tau$ from its
complement, and no at distance greater than $\tau$ from the body.
In between, replies may be arbitrary and need not be monotone on a ray.
Use $\tau=\xi/(32H^2)$. Query $y/b$ for all points of a grid on
$[1,H]$ of spacing at most $\xi/4$, including the endpoints. Let
$b_0$ be the smallest yes, defaulting to $H$ and always allowing $H$
by the inner ball. Return
\[
 \hat r=\min\{H,(1+H\tau)b_0\}.
\]
Every yes lies in $K+\tau B_d\subset(1+H\tau)K$, which proves
feasibility. If $b\ge(1+4H\tau)r(y)$, the inner ball and convexity
put a ball of radius $(1-r(y)/b)/H>\tau$ around $y/b$ inside $K$.
Consequently $b_0\le(1+4H\tau)r(y)+\xi/4$, even if the threshold
exceeds $H$. Thus $\hat r-r(y)\le5H^2\tau+\xi/4<\xi$.
All endpoints for one objective batch share this membership batch.
Including final projection, charging both kinds of requests gives
at most $2T+1$ batches for $T$ objective batches, at polynomial width.
The calibrated inner ball is essential to this guarantee. For a
sequential reduction with approximate geometric access and a different
output convention see Lee, Sidford and Vempala~\cite{LSV}.

\lead{Linear optimization}
Exact linear optimization alone also gives the required certificate. At a midpoint $b$ put $z=y/b$ and $\tau=\xi/(8H^2)$.
Find $u_0\in K$ with
$\|u_0-z\|_2^2\le\operatorname{dist}(z,K)^2+\tau^2$.
For the elementary conditional-gradient bound~\cite[Theorem 1]{Jag},
start at $v=0$ and minimize $\langle v-z,s\rangle$ over $s\in K$.
Move from $v$ toward a minimizer by fraction $\gamma=2/(j+2)$ at step
$j\ge0$. Expansion of the square, convexity and diameter at most two
give $h_{j+1}\le(1-\gamma)h_j+4\gamma^2$ for the excess squared distance.
Since $h_0\le1$, induction gives $h_j\le16/(j+2)$.
Thus $O(\tau^{-2})$ calls suffice.

If $\|u_0-z\|_2>\tau$, then $z\notin K$, so raise the lower endpoint
to $b$. Otherwise $z\in K+\tau B_d\subset(1+H\tau)K$. Replace the upper
endpoint by the smaller of its old value and $b(1+H\tau)$.
An interval of length $w$ contracts to length at most $w/2+H^2\tau$.
After $O(\log(2H/\xi))$ steps the length is below $\xi$ and the upper
endpoint is certified feasible. All of these decisions precede any
objective reply. The cost is polynomial in $H$ and $1/\xi$.

\subsection{Implementing the value measurements}\label{sec:high}

First recall the feasible measurements of~\cite[\S\S2.1--2.2]{PL}.
For value access include $f(0)$ in the batch and subtract it from each
$f(u)$ before rounding. For subgradient access let $M$ be a positive
integer and query $t_j u$ with $t_j=(j+1/2)/M$, $0\le j<M$. These
points are interior even when $u$ is on a face. Testing small increments
of both signs gives $|\langle p,v\rangle|\le\|v\|_D$ at every such point.
The selected directional slopes $\langle p_{t_j u},u\rangle$ lie in
$[-1,1]$. In each cell both the chord slope and the selected slope lie
between the inward endpoint derivatives. These intervals are ordered by
convexity, so their lengths sum to at most two. Consequently
\begin{equation}\label{eq:ray}
 \left|\frac1M\sum_{j=0}^{M-1}\langle p_{t_j u},u\rangle
              -(f(u)-f(0))\right|\le 2/M .
\end{equation}
In the original coordinates pair each reply with the mapped displacement
from the chart center. Only bounded scalar comparisons and arithmetic
at the oracle boundary are needed after pairing or subtracting.
Neither interface has to produce a subgradient of $e$ or $g$.

\lead{Error in a row}
Let $n$ be the scale of Appendix~\ref{app:frame} for its dyadic input
$\delta$. Take $\xi=n^{-300020}$ and $M=n^{300010}$.
Round each scalar reading after differencing or pairing to error $\xi$.
The change in the endpoint costs at most $\xi$ and the multiplier
changes by at most $\xi$. Since $1\le r(y)\le\hat r\le H$, the induced
error in $g(y)$ is bounded by
\[
 \frac{3\xi+H(2\xi+2/M)}{5H}< n^{-300000}.
\]
Use the exact baseline $g(0)=0$. All rays for the requested batch can
be specified simultaneously.

The frame algorithm uses its own radial extension on $B_d$.
On its sampling window the second multiplier is at most $n^{30}$.
Each clipped scalar summand uses at most two such endpoints, with
sensitivity at most $n^{48300}$ as shown in
\S\S\ref{sec:7.1}--\ref{sec:7.3}. Even
$4n^{48300+30-300000}<n^{-30000}$. This leaves room for the internal
rounding errors. We apply the estimate on the actual history, before
the next decision. In particular the conditional expectations involving
two probes are computed for ideal values first. The possible joint
choice of supporting slopes contributes only a deterministic error.
All these estimates apply even if a perturbation changes the next decision.

\lead{One subgradient per endpoint}
In fact we can use just one random midpoint for each occurrence of an
endpoint in a sampled row. Here an occurrence is counted separately
even when the two probes in \eqref{frame:23} request the same point.
This saves a factor $M$ in objective calls for the ray simulation.
The averaging now takes place across the sample rows. We give the
details because the oracle may choose ties after seeing the full batch.

First condition on the history, the Gaussian samples, all probe indices,
and the certified endpoints for a batch, before choosing any ray indices.
Independently for every occurrence choose one of the $M$ midpoints
uniformly using $\log_2 M$ bits. For analysis fix the right derivative
of $t\mapsto f(tu)$ at each midpoint as a reference reading. Its mean
is within $2/M$ of $f(u)-f(0)$ by \eqref{eq:ray}. The width of the
subdifferential interval at the chosen point has conditional expectation
at most $2/M$, since the sum of all jumps is at most two. Except with
probability at most $2n^{100000}/M$ per occurrence this width is at most
$n^{-100000}$. On the simultaneous event, any joint selection of
supports changes a clipped entry by less than $n^{-30000}$ after
including the factors of \S\ref{sec:7.3}.

Before arithmetic rounding, each scalar entry with the prescribed
likelihood clipping is affine in each separate endpoint reading.
In \eqref{frame:23} the product uses two independent ray indices
conditional on everything fixed above. Hence the conditional mean of
the reference entry is exactly its evaluation at the separate means.
The preceding row error estimate therefore applies to this conditional
mean. The reference rows are conditionally independent. This step is taken
after the membership replies. To compare their means with ideal rows,
use the uniform endpoint error pathwise, even when the membership
answers depend on every Gaussian sample in the batch. With any
readings in $[-1,1]$ the same magnitude and candidate Lipschitz bounds
$n^{48300}$ apply, since the readings do not depend on the local
candidate. Apply the bounded-average estimate and the same theoretical
mesh as in \S\ref{sec:7.3} once more to these rows. This gives
deviation at most $2n^{-12000}$ uniformly, except with probability
smaller than $n^{-2000}$ over all pools. Combining the two concentration
steps preserves the stated errors for values, gradients and auxiliary
measurements. In particular we never assume independence of the actual
subgradient replies.

\lead{Width and arithmetic}
By \S\ref{sec:7.3}, values (including baselines) or the single random
midpoint rule use fewer than $n^{162000}$ objective calls in total.
The deterministic ray alternative multiplies the endpoint count by $M$.
Even after a union bound the extra failure probability from the jumps is
below $n^{-2000}$. The same reasoning works if relative value differences
or the scalar pairings are only supplied to absolute error $\xi$.
The grid for weak membership takes $O(H/\xi)$ requests per endpoint,
so $n^{470000}$ bounds the combined number of queries, including
geometry in that model. With $X_0=2d/\eps$ we have $2d/\delta\le80X_0^4$.
Thus, for example, $Q_0=(2^{65544}X_0^4)^{324000}$ suffices for
objectives alone by \S\ref{sec:1}. The exponents are deliberately loose.

The work is polynomial by \S\S\ref{sec:chart}--\ref{sec:radialtests}
and \S\ref{sec:7}. If the chart and inverse are supplied as rationals,
take an integer upper bound for $H$ within the stated budget. All
membership requests and objective points may then be rational, by the
inward rounding in \S\ref{sec:7}. The grid, radial multipliers, mapped
displacements and dyadic ray parameters have bit lengths polynomial in
the chart length and $n$, using the internal bit bounds of
\S\ref{sec:7.5}. This conditional statement uses bounded relative
readings. It does not bound the cost of subtracting raw real values,
computing a chart or implementing an oracle on arbitrary input data.

On the accurate paths of \S\ref{sec:8} the ball gap is at most $\delta$.
Return the certified inward endpoint within $\eps/8$ in $D$ of the
radial image. The original gap is at most $5H\delta+\eps/8\le3\eps/8$.
On every other path return a feasible endpoint or the chart center,
of gap at most one. The exceptional probability is below
$n^{-80}<\eps/8$. This proves both guarantees in \eqref{eq:upper}.

\section{A quotient that retains slopes after any prefix}\label{sec:quotient}

A comparison point must lift to $K$. In contrast, the Lipschitz bound
tests slopes on all of $D=K-K$. We will use one linear map for both
purposes. The extra requirement is that after imposing as many as half
the image dimension in homogeneous linear constraints, the admissible
slopes still have substantial mean support.

For a body $C$ in $j$ dimensions set $\vr(C)=(|C|/|B_j|)^{1/j}$, with
$j$-dimensional volume. Write $w(C)=\EE h_C(G)$ for Gaussian width, with $G$ standard
normal in that space, and $N(C,U)$ for the least number of translates
of $U$ covering $C$.

\Needspace{12\baselineskip}
\begin{lemma}[Projection]\label{lem:proj}
For $d\ge2$ there are $c\in K$ and a surjective linear map $P:E\to\RR^m$,
$m=\lfloor d/2\rfloor$, such that, writing
$K'=P(K-c)$, $D'=PD=K'-K'$ and $V=(D')^\circ$, one has
\begin{equation}\label{eq:proj}
 B_m\subset K',\qquad V\subset\tfrac12 B_m,\qquad
 \vr(\proj_F D')\le2^{610}\quad(\dim F\ge m/2).
\end{equation}
In the same coordinates one may require, with absolute constants,
\begin{equation*}
 W:=\max\{1,w(D')/\sqrt m\}=O(\log(2d)),\qquad
 R_*:=\max_{u\in D'}\|u\|_2=O(\sqrt d).
 \tag{4a}\label{eq:width}
\end{equation*}
\end{lemma}

\lead{A short route from Milman--Pajor}
For \eqref{eq:proj} alone, the conclusion up to an absolute constant follows from
Milman and Pajor~\cite[Theorem 8]{MP}. They give an affine position
centered at the centroid and a rank $m$ projection for which the
projection of the symmetric core contains $B_m$ and $\vr(K')\le C$
for an absolute $C\ge1$. The affine translation pulls back to $c\in K$.
Thus $2B_m\subset D'$ and $|D'|\le4^m|K'|$ by the overlap argument below.
For each $k$-plane $F$, every point of $\proj_F(D'/2)$ has a lift in $D'/2$.
Adding $B_m\cap F^\perp$ to that lift stays in $D'$ by convexity.
Integrating over the fibers gives
\[
 |D'|\ge 2^{-k}|\proj_F D'|\,|B_{m-k}|,\qquad
 \vr(\proj_F D')\le2(4C)^{m/k}\le2(4C)^2
 \quad(k\ge m/2),
\]
since $|B_m|\le |B_k||B_{m-k}|$ and $|B_0|=1$.
The same quotient therefore works for all later subspaces, even if they
are chosen adaptively. For \eqref{eq:width} we will reserve a large subspace before
choosing the quotient. The proof also gives the numerical bound in
\eqref{eq:proj}.

\begin{proof}[Proof of Lemma~\ref{lem:proj}]
The reflection overlap $|K\cap(z-K)|$ integrates to $|K|^2$ on $2K$
in affine coordinates. Choose $z=2c$ with
$S=(K-c)\cap(c-K)$ of volume at least $2^{-d}|K|$.
Then $S$ is symmetric and $2S\subset D$. We need only the weaker
form $|D|\le4^d|K|$ of the Rogers--Shephard inequality~\cite{RS}.
Indeed $|K\cap(K+z)|$ integrates to $|K|^2$ and is at least
$2^{-d}|K|$ on $D/2$. For $z=(a-b)/2$ with $a,b\in K$ the intersection
contains $(K+a)/2$. A maximal packing of translates of $S/2$
with centers in $D$ has size at most
\[
 \frac{|D+S/2|}{|S/2|}\le (5/2)^d\,\frac{|D|}{|S|}\le20^d .
\]
Translates of $S$ at the packing centers cover $D$.

By Lemma~B in Appendix~\ref{app:geometry} there is an invertible $T$
such that $TS$ and $(TS)^\circ$ can each be covered by $2^{70d}$ unit
balls. Hence $TD$ is covered by $2^{75d}$ unit balls. The polar cover
will give an inner ball in a quotient.

\lead{Reserving a subspace}
Write $C=TD$. We have $\vr(\proj_F C)\le 2^{75d/k}$ for every
$k$-plane $F$, by projecting the cover. Use the symmetric
$MM^*$ bound \eqref{geo:1} with distortion budget $d$, and rescale,
to choose an invertible $U$ such that
\[
 w((UC)^\circ)=\sqrt d,\qquad w(UC)\le C_1\sqrt d\log(2d).
\]
Also take a symmetric John position $B_d\subset JC\subset\sqrt d B_d$.
We need the two bounds on $UC$ and $JC$ in the original coordinates,
but only along a common large subspace.

For either $L=U$ or $L=J$, $w(L^{-\top} C^\circ)\le\sqrt d$.
Let $F$ be the span of the right singular vectors of $L$ with singular
values below $\nu=2^{-1210}$. If $k=\dim F\ge d/16$, polar integration
as in Lemma~\ref{lem:sup} gives
\[
 w(C^\circ\cap F)\ge \frac{\EE\|G_k\|_2}{\vr(\proj_F C)}
 \ge 2^{-1200}\sqrt{2k/\pi},
\]
where $G_k$ is standard normal in $F$ and
$\|G_k\|_2\ge\|G_k\|_1/\sqrt{k}$. On $F$ the map $L^{-\top}$
expands lengths by at least $\nu^{-1}$. Gaussian comparison
(see the proof of \eqref{geo:3}) would then give
\[
 w(L^{-\top}C^\circ)\ge\nu^{-1}w(C^\circ\cap F)>\sqrt d,
\]
contradicting the choice of $L$. We use comparison for compact sets by taking
increasing finite nets and using domination by a constant times the
Gaussian norm.

Intersect the two good right singular subspaces to obtain $E_1$
of dimension $>7d/8$. For $x\in\RR^d$,
$\|\proj_{E_1}x\|_2\le\nu^{-1}\|Lx\|_2$ for both maps.
Consequently every projection of $C$ onto a subspace of $E_1$ has
radius at most $\nu^{-1}\sqrt d$ by the John bound, and width at
most $\nu^{-1}w(UC)$ by the same comparison of increments.

\lead{Selecting the quotient}
Choose a rotation-invariant $m$-plane $E_0$ in $E_1$ and put
$R=2^{200}$. If $(TS)^\circ\cap E_0$ reaches radius $R$, the
projection onto $E_1$ of some covering center has norm at least
$R-1$ and distance at most one to $E_0$.
For a fixed such projected center $y$ put $p=(R-1)^{-1}$ and
$l=\dim E_1-m\ge3d/8$. By rotation invariance the squared relative
distance has law $X/(X+Y)$ for independent chi-squares with $l,m$
degrees of freedom. Thus
\[
 \Pr\big(\operatorname{dist}(y,E_0)\le1\big)
 \le\Pr(X\le2p^2Y)
 \le(1+1/(4p^2))^{-l/2}2^{m/2}
 \le(4p)^l\le(8/R)^{3d/8}.
\]
Use exponential Markov on $-X/(8p^2)+Y/4$ and $m\le 2l$.
Since $2^{70d}(8/R)^{3d/8}<1$, some plane has
$(TS)^\circ\cap E_0\subset RB_{E_0}$. Polarity in $E_0$ gives
$R^{-1}B_{E_0}\subset\proj_{E_0}TS$.
Indeed $(\proj_{E_0}C)^\circ_{E_0}=C^\circ\cap E_0$ by support,
and an exterior point is separated by the normal at its nearest point.

Identify $E_0$ with $\RR^m$ and put $P=R\proj_{E_0}T$. The inner
inclusion follows from $S\subset K-c$. Hence $2B_m\subset D'$.
Every $k$-dimensional projection of $D'$ is covered by $2^{75d}$
balls of radius $R$. For $k\ge m/2$ we have $d/k\le5$ (check
$d\le4$ separately), giving $\vr(\proj_F D')\le2^{575}<2^{610}$.
The width and radius estimates on $E_1$ give \eqref{eq:width}.
\end{proof}

\begin{lemma}[Uniform support]\label{lem:sup}
Let $G$ be standard Gaussian in $\RR^m$ and $h^0$ the Euclidean projection
of $G/\sqrt m$ onto $B_m$. For every subspace $H$ of dimension at most $m/2$,
\begin{equation}\label{eq:sup}
 \EE h_{V\cap H^\perp}(h^0)\ge b,\qquad b=2^{-620}.
\end{equation}
\end{lemma}
\begin{proof}
Put $F=H^\perp$, $k=\dim F$ and $C=\proj_F D'$.
Since $V\cap F=C^\circ_F$, the support in \eqref{eq:sup} equals
$\gamma_C(\proj_F h^0)$. If $U$ is uniform on the unit sphere in $F$
and $\rho_C$ denotes the radial function, polar integration gives
\[
 \EE\gamma_C(U)=\EE[1/\rho_C(U)]
 \ge(\EE\rho_C(U)^k)^{-1/k}=1/\vr(C).
\]
The projection to $F$ of a uniform unit direction has independent
uniform direction in $F$ and length of mean at least its mean square
$k/m\ge1/2$. This follows by rotation invariance, also when $k=1$.
The independent factor $\min\{1,\|G\|_2/\sqrt m\}$ has mean at least
$1/24$. Indeed $Z=\|G\|_2^2$ has mean $m$ and second moment
$m(m+2)\le3m^2$. Apply Cauchy--Schwarz to
$\EE[Z\mathbf1_{\{Z\ge m/2\}}]\ge m/2$ to get probability at least $1/12$.
Now $2^{-610}/48>b$.
\end{proof}

The section of the polar in this proof is essential. For example, let
$K=[-R,R]\times[-1,1]$, $R>1$. Then $(0,1/2)$ belongs to $(K-K)^\circ$,
but its projection onto the diagonal has support $(R+1)/2>1$ on $K-K$.
Orthogonal projection of feasible slopes can destroy feasibility.

\section{A finite family with exact local agreement}\label{sec:finite}

Think of $h_i$ as a direction first revealed in round $i$. To distinguish
two futures a strategy might magnify a tiny difference by querying far
from $K$. We will compare the scores at a common argument, so that the
unbounded part cancels before we estimate any error. Two discounts serve
different purposes. The displacement $a_i$ sets the length contributed
by direction $i$ to the comparison point. The ratio $w_i/a_i$ sets the
Lipschitz constant of its score.

\subsection{Parameters and finite bound}
Use the projection and $b$ of Lemmas~\ref{lem:proj} and~\ref{lem:sup}.
For integers $Q\ge1$ and $1\le N\le m/2$ put
\begin{equation}\label{eq:params}
 \begin{gathered}
 U_0=\log(10^4(Q+1)d^4),\qquad t=16\sqrt{U_0/m},\qquad
 \eta=\delta_0=b/8,\\
 B_0=16/b,\qquad C_0=8(1+B_0)/b,\qquad
 r=1-B_0t,\quad q=(1+C_0t)^{-1},\quad s=rq .
 \end{gathered}
\end{equation}
Assume $t\le b/64$, so $3/4\le r<1$ and $0<s<r$. Set
\begin{equation}\label{eq:scales}
 A=\frac{1}{32\sqrt{\sum_{i=0}^{N-1}r^{2i}}},\qquad
 a_i=A r^{i-1},\qquad w_i=A s^{i-1},\qquad
 \rho=\frac{\eta a_N}{128}\max\{t^2,t/W\}.
\end{equation}

\begin{theorem}[Finite lower bound]\label{thm:finite}
Consider any randomized strategy using at most $N-1$ batches of width
$Q$ and returning $X\in K$. It may query arbitrary centers $x$ in
$\operatorname{aff}K$ and receive the full restriction of the objective
to $x+\rho D$. Assume for each fixed input that the event in
\eqref{eq:gap} is measurable in the strategy's private seed.
There is a fixed $C^\infty$ strictly convex function on this affine hull,
globally $1$-Lipschitz for $\|\cdot\|_D$, such that
\begin{equation}\label{eq:gap}
 \Pr\{\gap_f(X)\ge b w_N/8\}\ge .99 .
\end{equation}
The objective is fixed before the seed and can be chosen with
the curvature bounds in \eqref{eq:curvature}. A single finitely supported
distribution for the given $K,N,Q$ gives the same probability bound
over the choice of function for every deterministic strategy. If only success at a given $\eps<b w_N/8$ is measurable,
one can instead conclude $\Pr\{\gap_f(X)>\eps\}\ge .99$ for a fixed input.
\end{theorem}

\subsection{The slopes and a feasible comparison point}\label{sec:slopes}

Draw independent copies of $h^0$ from Lemma~\ref{lem:sup}. Round each
coordinate toward zero to a multiple of $t/(8\sqrt m)$, obtaining
$h_1,\ldots,h_N$. The columns are independent, centered by symmetry,
finitely supported in $B_m$ and within $t/8$ in Euclidean norm of the
original draws. Form all spans \emph{after} rounding. This avoids a
continuity assumption about the span of nearly dependent vectors.

For a compact convex $U\subset V$ containing zero set
\[
 \Lambda_U(z)=\max_{v\in U}\{\langle v,z\rangle-\eta\|v\|_2^2/2\}.
\]
It is convex, nonnegative and $1$-Lipschitz for both the Euclidean and
$D'$ norms. It is even whenever $U=-U$. The unique maximizer $v_U(z)$ is
the Euclidean projection of $z/\eta$ onto $U$. Adding two projection
inequalities and using $U\subset (D')^\circ$ gives
\begin{equation}\label{eq:stable}
 \eta\|v_U(z)-v_U(z')\|_2^2
 \le\langle v_U(z)-v_U(z'),z-z'\rangle
 \le 2\|z-z'\|_{D'} .
\end{equation}
The final estimate allows perturbations to be measured in the original
norm independently of the Euclidean size of the image.

Let $H_i=\operatorname{span}(h_1,\ldots,h_{i-1})$,
$V_i=V\cap H_i^\perp$, and put
\begin{equation}\label{eq:raw}
 \begin{aligned}
 V_i^+&= V_i\cap\bigcap_{j>i}\{v:|\langle v,h_j\rangle|\le t\},\\
 F(y)&=\max\left\{0,\ \max_{1\le i\le N}
     w_i\big[\Lambda_{V_i^+}(y/a_i-h_i)-\delta_0\big]\right\}.
 \end{aligned}
\end{equation}
There is no slab on $h_i$ in its own score. The earlier columns are
annihilated and the later ones are constrained by slabs. The Lipschitz
constant of score $i$ in $D'$ is at most $w_i/a_i=q^{i-1}\le1$.
Thus $F_0(x)=F(P(x-c))$ is convex and $1$-Lipschitz in $D$, because
$P D=D'$ implies $\|Pz\|_{D'}\le\|z\|_D$.

Take $u=\sum_i a_i h_i$. In score $i$ the translation cancels its own
column exactly and every earlier column has zero pairing. The tail costs
at most
\[
 t\sum_{j>i}r^{j-i}\le t/(1-r)=b/16<\delta_0.
\]
Consequently $F(u)=0$. Independence and centering give
$\EE\|u\|_2^2\le\sum_i a_i^2=1/1024$. With probability at least
$1-1/1024$, $u\in B_m\subset P(K-c)$. On this event a point
$x_0\in K$ has $P(x_0-c)=u$. We use this inclusion only at the end,
leaving the column distribution unconditioned.

\subsection{What a simulated batch can disclose}\label{sec:simulation}

Fix a deterministic strategy, pad early stops and extend the strategy
arbitrarily on histories outside its promise. Run it on simulated replies.
The centers in batch $i$ will depend only on $h_1,\ldots,h_{i-1}$.
At that batch keep the zero term and the terms $l\le i$ of
\eqref{eq:raw}. In each such term keep only slabs with $l<j<i$.
In particular, even the old terms drop the slab for the current column.
Denote this relaxed maximum by $F_i$. The reply is obtained from $F_i$
by the same pullback and smoothing used for $F$ in \S\ref{sec:fixed}.
It depends on the prefix through $i$. At stage $N$ take the simulated
output as one last center. The simulation never tests its own correctness.

\Needspace{16\baselineskip}
\lead{Example with five columns}
At stage $i=3$ the centers can depend on $h_1,h_2$.
In the table, $0$ means exact annihilation, a dash denotes the
term's own column and $t$ bounds the absolute pairing in a slab.
Parentheses mark slabs dropped from the retained rows in $F_3$.
\begin{center}
\small
\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}lccccc l@{}}
\toprule
Score & $h_1$ & $h_2$ & $h_3$ & $h_4$ & $h_5$ & Role at stage 3\\
\midrule
$1$ & --- & $t$ & $(t)$ & $(t)$ & $(t)$ & Old, with one retained slab\\
$2$ & $0$ & --- & $(t)$ & $(t)$ & $(t)$ & Old, with no retained slab\\
$3$ & $0$ & $0$ & --- & $(t)$ & $(t)$ & Current, relaxed to $V_3$\\
\midrule
$4$ & $0$ & $0$ & $0$ & --- & $t$ & Omitted, $V_4^+\subset V_3$\\
$5$ & $0$ & $0$ & $0$ & $0$ & --- & Omitted, $V_5^+\subset V_3$\\
\bottomrule
\end{tabular}
\end{center}
The old maximizers can therefore be fixed before $h_3$ is drawn.
The new one can depend on $h_3$, and we test it only against $h_4,h_5$.

We record the concentration estimate used to compare real and simulated
replies. If $p$ is $1$-Lipschitz for the Euclidean norm and $G$ is standard
Gaussian, then
\[
 \Pr\big(|p(G)-\EE p(G)|>u\big)\le2\exp(-2u^2/\pi^2).
\]
For a proof, introduce an independent $G'$ and use Jensen's inequality
to bound the centered exponential moment by that of $p(G)-p(G')$.
Integrate the derivative along $G\cos v+G'\sin v$ for
$0\le v\le\pi/2$ and use Jensen again with uniform $v$.
At each $v$ the velocity is standard Gaussian and independent of the
position. The exponential moment at parameter $\lambda$ is therefore at
most $\exp(\pi^2\lambda^2/8)$. Optimize in both signs. Convolution with
smooth approximate identities preserves the Lipschitz constant and
justifies the derivative step. The metric projection defining $h^0$ is
$1/\sqrt m$-Lipschitz as a function of $G$ by the projection inequality.

At a simulated center $x$ write $y=P(x-c)$ and $z=y/a_i$. We ask for
two properties.
\begin{enumerate}
\item Test each older term against every omitted slab $j\ge i$.
Its relaxed slope set and its translation are fixed by the prefix
before $i$. Test the current term only against $j>i$, conditioning
also on $h_i$. When $t^2\ge t/W$ test the maximizer at the center.
Otherwise test \emph{all} maximizers in the $2\rho D$ neighborhood.
Require every tested absolute pairing to be at most $t/2$.
\item For every $j\ge i$ require $\Lambda_{V_i}(z-h_j)$ to differ by
at most $t$ from the \emph{same} conditional mean
$\mu=\EE\Lambda_{V_i}(z-h^0)$, where $h^0$ is an independent unrounded
column. All the comparisons use $V_i$.
\end{enumerate}
\lead{The cost of testing a continuum of slopes}
For the first property let $v(u)$ be the relaxed maximizer of term
$\ell\le i$ at the displaced argument $y+2\rho u$, $u\in D'$.
Condition as just specified. This entire map is fixed before drawing
the column used in the test. By nonexpansiveness of Euclidean
projection,
\[
 \|v(u)-v(u')\|_2\le \frac{2\rho}{\eta a_\ell}\|u-u'\|_2 .
\]
For the larger radius, where
$\rho=\eta a_N t/(128 W)$, put
$Z(G)=\sup_{u\in D'}|\langle v(u),G\rangle|/\sqrt m$.
Subtract $v(0)$ and bound the absolute supremum of the increments
by the sum of their positive and negative suprema. Both include
zero and have the same expectation. Gaussian comparison of increments
as in \eqref{geo:3} yields
\[
 \EE Z(G)\le \frac{1}{2\sqrt m}
       +\frac{4\rho}{\eta a_\ell}\frac{w(D')}{\sqrt m}
 \le t/8.
\]
Here $v(u)\in V\subset B_m/2$. In particular $Z$ is
$1/(2\sqrt m)$-Lipschitz, and radial clipping of $G/\sqrt m$
can only decrease the supremum. The same bounds hold for the
singleton test. Rounding a column costs at most $t/8$ in any
pairing, simultaneously. Thus deviation at most $t/4$ suffices.
For the second property use the $1/\sqrt m$ Lipschitz bound on the
unrounded scalar and the same rounding allowance. The conditional
failure probability per test is at most
$2\exp(-mt^2/(8\pi^2))\le 2e^{-U_0}$, counting the entire supremum
as one test.

As a function of $z$ the conditional mean is convex and even, hence
minimized at zero. Test a support maximizer from Lemma~\ref{lem:sup}
there and pay the quadratic cost. On the stated events,
\begin{equation}\label{eq:mean}
 \mu\ge b-\eta/2,\qquad
 U:=\Lambda_{V_i}(z-h_i)-\delta_0
 \ge b-\eta/2-t-\delta_0\ge b/2 .
\end{equation}
This holds for every realized prefix, with no restriction on $z$.
There are at most $(Q+1)d$ centers and at most $d^2$ slab and $d$
score tests per center. Integrate each conditional bound separately
and apply a union bound. Including liftability of the comparison point
the failure probability is at most
\[
 4(Q+1)d^3 e^{-U_0}+1/1024<.01 .
\]
No suffix is conditioned on earlier tests having succeeded.

\subsection{Equality throughout the neighborhood}\label{sec:equality}

\lead{Retained scores}
When $t/W>t^2$, the preceding supremum already certifies every
omitted constraint throughout the neighborhood. Otherwise the
center tests suffice. Under any displacement in $2\rho D$, the change in the maximizing
slope of term $l\le i$ has Euclidean norm at most
\[
 \sqrt{4\rho/(\eta a_l)}\le t/\sqrt{32}<t/2
\]
by \eqref{eq:scales} and \eqref{eq:stable}, since $a_l\ge a_N$.
The columns have norm at most one. Hence the new relaxed maximizers
remain feasible for the full sets. Dropping constraints can only increase
the maximum, so this proves exact equality of each retained score
throughout the neighborhood, including at ties.

\lead{Future scores}
For $j=i+k$, $k\ge1$, we have $V_j^+\subset V_i$ because every preceding
column is annihilated. For any $v\in V_i$ multiply the expression at
$r^{-k}z-h_j$ by $r^k$ and subtract the expression at $z-h_j$, including
$-\delta_0$ in both. The entire term $\langle v,z\rangle$ cancels.
The difference is
\[
 (1-r^k)\big(\langle v,h_j\rangle+\eta\|v\|_2^2/2+\delta_0\big)
 \le2(1-r^k).
\]
Maximize over the common relaxed set and use the two deviations from
$\mu$. The future score in units of $w_i$ satisfies
\begin{equation}\label{eq:discount}
 \frac{w_j}{w_i}\big[\Lambda_{V_j^+}(y/a_j-h_j)-\delta_0\big]
 \le q^k\big[U+2t+2(1-r^k)\big]
 \le q^k\big[U+2t+2kB_0t\big].
\end{equation}
The current score in those units is $U$. Bernoulli's inequality and
\eqref{eq:mean} give
\[
 (q^{-k}-1)U\ge k C_0t\, b/2=4(1+B_0)kt .
\]
Hence at most half of $(q^{-k}-1)U$ is needed for the two error
terms in \eqref{eq:discount}. The lead in original units is at least
\[
 w_i U(1-q^k)/2\ \ge\ b t w_i/8,
\]
where $1-q\ge t/2$ since $C_0\ge1$ and $t\le1$. The two Lipschitz
constants are at most $w_i/a_i$, so a displacement in $2\rho D$
costs at most $4\rho w_i/a_i \le b t w_i/256$. This proves exact
agreement of the maxima throughout the neighborhood, however distant
the center. Using a common Lipschitz bound of one would lose the ratio
$a_N/w_N$ in the radius.

\subsection{Smoothing and selection of a fixed input}\label{sec:fixed}

Use a centered smooth probability density $\phi$ supported in $\rho D$.
We specify the kernel to record the amount of regularity available.
Take symmetric John coordinates $J_0$ for $D$~\cite{John}, so that
$B_d\subset J_0D\subset\sqrt d B_d$. In these coordinates convolve
the uniform probability on $(\rho/2)B_d$ with an even smooth density
supported there, for example a normalized smooth radial bump. Pull this
probability back by $J_0$. For $c_0\in K$ fixed independently of the
columns, let
\begin{equation}\label{eq:smoothed}
 \begin{aligned}
 p_0(x)&=\sqrt{1+\|J_0(x-c_0)\|_2^2/d}-1,\qquad
 \lambda_0=bw_N/16,\\
 f(x)&=\tfrac12\big((F_0*\phi)(x)+\lambda_0 p_0(x)\big).
 \end{aligned}
\end{equation}
The Hessian of $p_0$ is positive definite. The function is globally
$1$-Lipschitz in $D$ and between zero and one on $K$. Thus $f$ is
smooth, strictly convex even along $\ker P$, and globally $1$-Lipschitz.
The same operations applied to $F_i(P(x-c))$ preserve exact agreement
on $x+\rho D$ by the agreement on $x+2\rho D$ before convolution.

For clarity the resulting curvature bounds are
\begin{equation}\label{eq:curvature}
 \frac{bw_N}{96d}\|v\|_D^2
 \ \le\ \nabla^2 f(x)[v,v]\ \le\ C\frac d\rho\|v\|_D^2 .
\end{equation}
The lower inequality holds on $K$, the upper one everywhere, with
an absolute $C$. Indeed the Euclidean Hessian of the radial function
$\sqrt{1+\|y\|^2}-1$ lies between $(1+\|y\|^2)^{-3/2}I$ and $I$.
Use $\|v\|_D\le\|J_0v\|\le\sqrt d\|v\|_D$. For the convolution,
first apply the smooth bump, preserving the Lipschitz bound. Under
translation by $hJ_0v$, the uniform ball density changes in $L^1$ by
at most $4|h|\,\|J_0v\|\,|B_{d-1}|/(\rho |B_d|)$ by slicing parallel
to the translation. The ratio is $O(\sqrt d)$ by integrating the
central slices of width $1/\sqrt d$. Apply this estimate to the first
directional derivative, bounded by $\|v\|_D$, and divide by $|h|$.

On the simultaneous event the actual histories agree inductively with
the simulated ones. At the final center, \eqref{eq:mean} implies
$F_0(X)\ge bw_N/2$. Centering and convexity ensure that convolution
cannot decrease this value. At the feasible lift $x_0$ the raw
function vanishes throughout $x_0+\rho D$, since in each bracket
the tail costs at most $b/16$ and the perturbation at most
$\rho/a_i<b/16$. Thus
\[
 \gap_f(X)\ge\tfrac12(bw_N/2-\lambda_0)>bw_N/8 .
\]
In particular we need no comparison of $\rho$ with the final score
weight $w_N$. This argument works at \emph{any} last center determined
by the simulated output, even one outside $K$, with the comparison still
made to $\min_K f$.

For every fixed seed the probability of this conclusion over the same
finite family exceeds $0.99$. Average the indicators of the \emph{actual}
measurable events in \eqref{eq:gap} over seeds and this finite family.
At least one fixed objective satisfies \eqref{eq:gap}. If measurability
is given only for success at $\eps<bw_N/8$, average the complement of
that event instead. This proves Theorem~\ref{thm:finite} without any
joint measurability condition on hypothetical histories.

\lead{Forcing the global minimizer into the interior}
Local agreement alone places no global minimizer in $K$. We can impose
this additional promise in Theorem~\ref{thm:finite} with radius $\rho/2$
and gap $bw_N/64$. The idea is to run the hard instance on a half-sized
copy of $K$ and use the space around it to smooth a fixed penalty.

Choose a John center $j$ of $K$, so $K-j$ contains $D/(2d)$ by
John's theorem~\cite{John}. Put
\[
 C=j+(K-j)/2,\qquad \Delta(x)=\operatorname{dist}_D(x,C),
 \qquad \tau=1/(32d).
\]
Then $C+4\tau D\subset\ri K$ since $C+D/(4d)\subset K$. Convolve
$(\Delta-\tau)_+$ with the centered kernel above at scale $\tau$ and
call the result $h$. This smooth convex function is $1$-Lipschitz,
vanishes on $C$ and satisfies $h\ge\max\{0,\Delta-2\tau\}$. Take
$c_0=j$ in \eqref{eq:smoothed} and use
\[
 g(x)=\tfrac18 f(2x-j)+\tfrac34 h(x).
\]
It is strictly convex and globally $1$-Lipschitz. For $x\notin\ri K$
we have $\Delta(x)\ge4\tau$ and $f(2x-j)\ge\min_K f-2\Delta(x)$ by
comparison to a nearest point in $C$ under the dilation. Hence
$g(x)\ge(\min_K f)/8+\Delta(x)/8$. On $C$ its minimum is
$(\min_K f)/8$. Compactness of $K$ now gives an interior global minimizer.

A reply on $x+(\rho/2)D$ uses only the old reply at $2x-j$ and the
fixed penalty. Take $2X-j$ as the last center in the preceding proof.
On the same simultaneous event
$g(X)-\min_K g\ge(f(2X-j)-\min_K f)/8>bw_N/64$.
The finite averaging argument applies directly to the new events.
The upper curvature bound becomes $O(d/\rho+d^2)$ by the same kernel
estimate. On $K$ the lower bound becomes $bw_N/(768d)$ in units of
$\|v\|_D^2$, since $\|J_0(2x-2j)\|/\sqrt d\le2$,
$5^{3/2}<12$ and the Hessian multiplier under the dilation is $1/2$.

\lead{Bounded projected radius}
If $D'\subset R_* B_m$, then $W\le R_*$, so the radius includes
the scale $\eta a_N t/(128R_*)$. For an ellipsoid one can take
$R_*=2$ by projecting in ball coordinates.
The Euclidean construction of~\cite[Theorem D]{PW} already exploits
the linear scale in $t$.

\subsection{An oblique example on a simplex}\label{sec:example}

Take $K'=\{x\in\RR^4:x_i\ge-1,\ \sum_i x_i\le2\}$. It contains $B_4$ by
Cauchy--Schwarz. The vertex differences give
\[
 V=\{v:\max(0,v_1,\ldots,v_4)-\min(0,v_1,\ldots,v_4)\le1/6\},
 \qquad
 h_V(z)=\frac{\|z\|_1+|\sum_i z_i|}{12}.
\]
Indeed the larger of the positive and negative masses receives the
available interval of width $1/6$. Take $h_1=(4,6,0,0)/8$,
$h_2=(2,-2,4,4)/8$ and $\eta=1/64$. Their inner product is $-1/16$.
The optimizer at $-h_1$ is $(-1,-1,0,0)/6$ and pairs to zero with $h_2$.
Thus the future slab costs nothing. A slab on $h_1$ itself would cap the
gain at $t$.

For $y/a_1=\lambda h_1$ the second argument is
$z=(\lambda/r)h_1-h_2$. The optimizer in $V\cap h_1^\perp$ is
$v=(0,0,-1,-1)/6$ for every $\lambda$. To see this, put
$w=z-\eta v-(\lambda/r-3/4)h_1$. Its entries are
$1/8,13/16,-1/2+\eta/6,-1/2+\eta/6$. Its negative mass is larger,
so $\langle w,v\rangle=h_V(w)$. Adding back the equality multiplier
gives the required first-order inequality. The earlier component can be
arbitrarily large even though the translations are oblique. This example
illustrates the comparison deterministically at rescaled parameters.

\subsection{A curvature bound independent of the last scale}\label{sec:smooth}

The factor $1/\rho$ in \eqref{eq:curvature} can be very large for an
accurate solve. It comes from smoothing all kinks, including those
between the first two scores, at the resolution needed by the last
one. We now round each competition between scores at its own scale.
The final convolution will only supply differentiability of all orders.

\Needspace{10\baselineskip}
\begin{smoothlemma}
In the interior-minimizer variant of Theorem~\ref{thm:finite}, with
radius $\rho/2$ and gap $bw_N/64$, the objective can instead be
chosen with the global bound
\begin{equation*}
 0<\nabla^2 g(x)[v,v]\le
 \frac{C}{A}\left(R_*^2+\frac{\log(1+N)}{t}\right)\|v\|_D^2
 \le C'\frac{d}{\sqrt t}\|v\|_D^2
 \qquad (v\ne0).
 \tag{14a}\label{eq:smooth}
\end{equation*}
The constants are absolute. The second inequality uses the projection
of Lemma~\ref{lem:proj}. Here we retain strict convexity and give up
the earlier numerical lower bound on the Hessian.
\end{smoothlemma}

\begin{proof}
Write $S_i(x)$ for the $i$th score after pullback, before taking the
maximum with zero. For $\|v\|_D=1$, on any line in direction $v$ the
absolute derivative and its Lipschitz constant are bounded by
\[
 L_i=\frac{w_i}{a_i},\qquad
 M_i=\frac{R_*^2 w_i}{\eta a_i^2}.
\]
Indeed the derivative of the regularized support is its unique
maximizer, by testing each optimum in the other problem. This map
is $1/\eta$-Lipschitz in Euclidean coordinates and $\|Pv\|_2\le R_*$.
Crucially,
\[
 \frac{w_i}{a_i^2}=\frac{1}{A}(q/r)^{i-1}\le\frac1A,
 \qquad r(1+C_0t)=1+(r C_0-B_0)t\ge1.
\]

\lead{A maximum with exact exclusion}
We use the regularization of a maximum as in Nesterov~\cite{Nes},
with two changes to the usual entropy on the simplex. We shift away
from zero so that the derivative at zero is finite, and weight the
penalties by the individual leads. Define $\Phi(0)=0$,
$\Phi'(p)=\log(1+Np)/\log(1+N)$ on $[0,1]$. Set
\[
 d_i=btw_i/64,\qquad
 B(x)=\max_{p_i\ge0,\ \sum_i p_i\le1}
       \sum_{i=1}^N \big[p_i S_i(x)-d_i\Phi(p_i)\big].
\]
This is convex, nonnegative and $1$-Lipschitz. On the neighborhoods
in \S\ref{sec:equality}, $S_i-S_j\ge(1/8-1/256)btw_i>d_i$ for
every $j>i$ at stage $i$. Positive mass on $j$ could be moved to $i$
at a strict gain since $0\le\Phi'\le1$. Consequently the full
maximum agrees exactly with its prefix, using the relaxed
scores there and allowing unused mass in both problems. This
prefix problem sets $p_j=0$ for $j>i$ and keeps the original $N$
in $\Phi$. Changing $N$ with the prefix would change even the
retained penalties.
At the final center $B\ge bw_N/2-d_N\ge7bw_N/16$ by testing the
last vertex. At a feasible lift $x_0$ it is zero throughout
$x_0+\rho D$, since all scores are nonpositive there.

\lead{Cost of changing the maximizing weights}
The maximizer $p$ is unique and continuous by compactness and
strict concavity. On a line the derivative of $B$ is $\sum_i p_i S_i'$
by the same two tests as above. Consider two points at distance $h$
on that line, with weights $p,\tilde p$. Set $u_i=p_i+\tilde p_i+1/N$
and $D_p=\sum_i L_i|p_i-\tilde p_i|$. Adding the optimality inequalities
and using $\Phi''(p)=1/((p+1/N)\log(1+N))$ gives
\[
 \sum_i\frac{d_i(p_i-\tilde p_i)^2}{u_i\log(1+N)}\le hD_p.
\]
As $\sum_i u_i\le3$, Cauchy--Schwarz gives
$D_p\le3h\log(1+N)\max_i L_i^2/d_i$, also when $D_p=0$.
The derivative of $B$ changes by at most $h\max_i M_i+D_p$.
Now $L_i^2/d_i\le64/(btA)$. This proves the first upper estimate
up to an absolute factor before convolution. Averaging translates
preserves the derivative bound. For the second estimate use
$A\ge\sqrt t/32$, $R_*^2=O(d)$ and $\log(1+N)/t=O(d)$.

\lead{Keeping the minimizer inside}
Use $f_B=((B*\phi)+\lambda_0 p_0/d^3)/2$ with $c_0=j$ and the
notation of \S\ref{sec:fixed}. Take
\[
 g(x)=f_B(2x-j)/8+3h(x)/(4d^2),
\]
where $h$ is the fixed penalty of that section. The perturbation
has positive definite Hessian, and the penalty now costs only $O(1)$
in the upper curvature bound. The global Lipschitz constant is at
most $1/4+3/(4d^2)\le1$.
When the lift exists, at $(x_0+j)/2$ the value is at most
$\lambda_0/(16d^3)$. Outside $\ri K$ the penalty alone contributes
at least $3/(64d^3)$, so the minimizer is interior.
At the final simulated center $2X-j$, convexity and centering
give $g(X)\ge7bw_N/256$. Subtracting the comparison value leaves
more than $bw_N/64$.

To enforce the promise on the whole finite family, replace a draw
with $\|\sum_i a_i h_i\|_2>1$ by the fixed function obtained with
all columns zero. The replacement has a lift. In round $i$ simulate $g$ using
the same dilation, penalty and
convolution, with the prefix maximum at $2x-j$ in place of $B$.
The simulation uses the original independent columns and never tests
for replacement. Thus the centers have the dependence required in
\S\ref{sec:simulation}.
On the simultaneous event no change occurred. The same probability
and averaging argument therefore applies.
\end{proof}

\Needspace{14\baselineskip}
\lead{Sharpness for this construction on a simplex}
On a $d$-simplex take $j$ to be the barycenter. This choice satisfies
$D/(2d)\subset K-j$ by barycentric coordinates. For every $g$ constructed
in the proof of Lemma~\hyperref[sec:smooth]{4A},
\[
 M:=\sup_{x\in K,\,\|v\|_D=1}\nabla^2g(x)[v,v]=\Theta(d/A).
\]
The upper estimate follows from \eqref{eq:smooth} since
$\log(1+N)/t=O(\sqrt{d\log(2d)})$.
For the reverse bound we perturb the comparison point independently
along vertex directions. The argument concerns this family alone.

Fix the columns after any replacement. Let $e_1,\ldots,e_n$ be the
vertices, $n=d+1$, and set $H=\operatorname{span}(h_2,\ldots,h_N)$.
The map $Tv=(\langle v,P(e_i-j)\rangle)_{i=1}^n$ is injective since
the vertex differences span $E$ and $P$ is onto. Put $F=T(H^\perp)$,
$k=\dim F\ge m/2$, so $n\le8k$. Writing $B_p^n$ for the unit
$\ell_p$ ball, we have
\[
 \tfrac12(F\cap B_\infty^n)\subset Y:=T(V\cap H^\perp)\subset B_\infty^n.
\]
For the first inclusion test vertex differences. For the second use
$e_i-j\in D$. The polar in $F$ of the cube section is
$C=\proj_F B_1^n$. This convex hull of $n$ signed pairs of length at
most one has volume at most $2^k\binom nk/k!$. Cone from zero over
the facets using simplices with $k$ vertices from distinct pairs.
Each has volume at most $1/k!$ by the determinant bound. Since
$|B_k|\ge(2/\sqrt k)^k$ and $k!\ge(k/e)^k$,
$\vr(C)\le e^2n/k^{3/2}\le64/\sqrt k$.
For a fresh standard Gaussian $G$ in $\RR^n$, polar integration as in
Lemma~\ref{lem:sup} gives
\[
 \EE h_Y(G)\ge\frac{\EE\|\proj_F G\|_2}{2\vr(C)}
 \ge k/256\ge n/2048.
\]
Clip each $G_i$ at $\pm8$ to obtain $\xi_i$. The loss in expectation
is at most $\EE\|G-\xi\|_1\le 2ne^{-32}$, so
$\EE h_Y(\xi)\ge n/4096$.

Take the lift $x_0$ and put
\[
 x_*=(x_0+j)/2,\qquad Z=\frac{A}{2n}\sum_{i=1}^n \xi_i(e_i-j).
\]
At $x_*$ each barycentric coordinate is at least $1/(2n)$.
Each partial sum changes any coordinate by at most $8A/n\le1/(4n)$.
The first score at $2(x_*+Z)-j$ uses the argument
\[
 A^{-1}\sum_{i=2}^N a_i h_i+ n^{-1}\sum_{i=1}^n\xi_i P(e_i-j).
\]
Testing only $V\cap H^\perp\subset V_1^+$ removes the first sum
and gives $h_Y(\xi)/n$ before the quadratic cost. Jensen's
inequality for the convolution and the test $p_1=1$ now give
\[
 \EE g(x_*+Z)\ge\frac{A}{16}
 \big(2^{-12}-\eta/2-\delta_0-bt/64\big)\ge 2^{-17} A .
\]
But $g(x_*)\le bA/256$. Add the independent summands of $Z$ one
at a time. The linear terms in Taylor's formula have conditional
mean zero. Since $\EE\xi_i^2\le1$ and $e_i-j\in D$,
\[
 \EE g(x_*+Z)-g(x_*)\le
 \frac M2\sum_{i=1}^n\frac{A^2}{4n^2}\EE\xi_i^2\le\frac{M A^2}{8n}.
\]
Comparing the two estimates proves $M=\Omega(d/A)$.

\section{From the finite gap to the dimension exponent}\label{sec:rates}

\subsection{Inverting the gap}\label{sec:invert}
We give the width dependence first. Fix any $\gamma>0$, use the
actual width in \eqref{eq:params}, and assume $d$ sufficiently large,
$Q\le\exp(c_{\rm w}(\gamma) d)$ and $0<\eps\le c_{\rm w}(\gamma)$ for a sufficiently
small constant $c_{\rm w}(\gamma)>0$. We claim
\begin{equation}\label{eq:wide}
 T_Q(K,\eps)=\Omega_\gamma\!\left(
 \min\left\{d,\eps^{-2},\frac{1+\log_+(\sqrt t/\eps)}{t}\right\}\right)
\end{equation}
even with an interior global minimizer and the neighborhood oracle at radius
\[
 c'_\gamma\,t^{3/2}\max\{t,1/\log(2d)\}
       \min\{1,\eps/\sqrt t\}^{\gamma}.
\]
By \eqref{eq:params}, $t\asymp\sqrt{\log((Q+1)d)/d}$.
Take the width constant small enough that $t\le b/64$.

Let $H_0=2B_0+C_0$. Since $B_0t\le1/4$,
$-\log s\le H_0t$. The geometric sum in \eqref{eq:scales} is at most
$N$ and at most $1/(1-r^2)\le1/t$. Thus
\begin{equation}\label{eq:invert}
 \frac{b w_N}{8}\ge c_1\max\{N^{-1/2},\sqrt t\}\exp(-H_0t(N-1)),
 \qquad c_1=b/256 .
\end{equation}
The exponential decay matters only once $N$ is comparable to $1/t$.
In particular it is the source of the logarithmic factor at high accuracy.
Put
\[
 \begin{gathered}
 z=\log_+(\sqrt t/\eps),\qquad M_*=\min\{d,\eps^{-2},(1+z)/t\},\\
 \kappa=\min\{1/(8H_0),(c_1/128)^2,\gamma/(2B_0)\},\qquad
 T=\lfloor\kappa M_*\rfloor,\qquad N=T+1 .
 \end{gathered}
\]
Decrease $c_{\rm w}(\gamma)$ further so that $t\le\kappa/4$ and
$\eps^2\le\kappa/4$. For $d\ge4/\kappa$ we have
$T\ge1$ and $N\le2\kappa M_*\le m/2$.

For $z=0$ we have $\eps\sqrt N\le\sqrt{2\kappa}$, and for $z>0$
we have $\eps\sqrt N\le\sqrt{2\kappa(1+z)}e^{-z}$.
In both cases the right-hand side of \eqref{eq:invert} divided by $\eps$
is at least
\[
 \frac{c_1\exp(z-(1+z)/8)}{\sqrt{2\kappa(1+z)}}>32 .
\]
The log derivative is $7/8-1/[2(1+z)]>0$ and the value at zero suffices.
Even after the factor eight in \S\ref{sec:fixed}, a gap exceeding
$4\eps$ with probability at least $0.99$ defeats both criteria. For
success alone average the failure indicators at $\eps$. Moreover
\[
 a_N\ge\tfrac1{32}\sqrt t\,\exp(-2B_0tT)
 \ge\tfrac1{32}\sqrt t\,e^{-\gamma(1+z)}.
\]
Together with \eqref{eq:scales} this proves the radius in
\eqref{eq:wide}, allowing for the halving in \S\ref{sec:fixed}.
For the construction in \S\ref{sec:fixed}, the strong convexity
modulus on $K$ is at least $\eps/(3d)$ since
$w_N>256\eps/b$.

For \eqref{eq:lower} take $\gamma=1$ and use the integer part of
$(2d/\eps)^a$ for $Q$. Now $t\asymp_{a,A_0}1/b_d$ and the third
entry in \eqref{eq:wide} is $O_{a,A_0}(\sqrt{d\log d})$.
Replacing $1/t$ by $b_d$ costs only a fixed factor because
$1+\log_+$ tolerates a fixed multiplicative change in its argument.
Also $\rho/2\ge\eta w_Nt/(256W)>\eps t/(8W)$. Since
$t\ge\sqrt{\log(2d)/d}$ and $W=O(\log(2d))$, this gives the radius
in Theorem~\ref{thm:main} with an absolute constant.
Use the accuracy cutoff for $\gamma=1$ as $c_*$.

For $\eps=d^{-\alpha}$ the logarithm in \eqref{eq:lower} before taking
the positive part is
\[
 (\alpha-1/4)\log d+\tfrac14\log\log(2d).
\]
This yields the three lower bounds in \S\ref{sec:main}. Combining the
last two with \eqref{eq:upper} proves the exponent in
Theorem~\ref{thm:main}. The sufficient dimension in this calculation
can be extremely large.

\Needspace{10\baselineskip}
\lead{Unit Lipschitz gradients}
Write $T_Q^{\rm sm}$ for the restriction to objectives satisfying
both unit Lipschitz bounds of \S\ref{sec:model}. For every fixed
polynomial width cap and $\eps=d^{-\alpha}$,
\begin{equation*}
 T_Q^{\rm sm}(K,\eps)=
 \begin{cases}
 \Omega\big((d^\alpha/\log(2d))^{1/3}\big), &0<\alpha<3/2,\\
 \Omega(b_d\log\log d), &\alpha=3/2,\\
 \Omega(\sqrt{d\log d}), &\alpha>3/2 .
 \end{cases}
 \tag{17}\label{eq:smrates}
\end{equation*}
Here and in the next comparison the constants may depend on $\alpha$
and the cap. First let $\alpha\ge3/2$ and take the actual width, so $t\asymp1/b_d$.
Fix an absolute $C_2$ large enough that $M=C_2 d/\sqrt t\ge1$
dominates the bound in \eqref{eq:smooth} for every allowed $N$.
Run the inversion \eqref{eq:wide} at tolerance $M\eps$ with
$\gamma=1$, using Lemma~\hyperref[sec:smooth]{4A}, and divide its functions
by $M$. Multiplying their replies back by $M$ preserves the transcript
at the original width. The gap scales by $1/M$.
The positive semidefinite Hessian bound implies the gradient claim
by Cauchy--Schwarz for its bilinear form and integration on segments.
At $\alpha=3/2$, $M\eps\asymp d^{-1/4}\log^{-1/4}(2d)$, so
$\sqrt t/(M\eps)\asymp\sqrt{\log(2d)}$. For larger $\alpha$ this
ratio gains a factor $d^{\alpha-3/2}$. In both cases $(M\eps)^{-2}$
and $d$ exceed the logarithmic entry of \eqref{eq:wide} eventually.

For $0<\alpha<3/2$ take an affine surjection $R$ from $\operatorname{aff}K$ onto a space of
dimension $k=\lfloor d^{2\alpha/3}\log^{1/3}(2d)\rfloor$. Pulling an
objective on $RK$ back by $R$ preserves both Lipschitz bounds since
the linear part maps $D$ onto $RK-RK$. Queries and the output project
directly, interiors map to interiors and slopes pull back by the
transpose. Gaps are unchanged, though strict convexity can be lost.
The same width is polynomial in $k$. With $t_k$ from \eqref{eq:params}
in dimension $k$, $k\eps\asymp t_k\asymp\sqrt{\log(2d)/k}$.
Thus $C_2 k\eps/\sqrt{t_k}\asymp\sqrt{t_k}$, and \eqref{eq:wide}
gives $\Omega(1/t_k)$ after rescaling. This proves \eqref{eq:smrates}.

The largest projected radius also matters.
If a quotient satisfying \eqref{eq:proj} has $R_*=O(d^{1/4})$,
the first bound in \eqref{eq:smooth} permits
$M=O(d^{3/4}\log^{1/4}(2d))$. At $\alpha=1$ this gives
$\Omega(b_d)$ rounds and above it $\Omega(\sqrt{d\log d})$.
For this calculation one can use just the $t^2$ radius in
\eqref{eq:scales}, so no additional mean-width assumption is required.

\subsection{Why the boundary permits fewer than square-root many rounds}\label{sec:boundary}

We give the ball argument of \cite[\S\S0.1 and 0.3]{PW} to distinguish
the power of $d$ from a sharp order at $\alpha=1/4$. Let $K=B_d$, so
$D=2B_d$. Use the $5$-Lipschitz extension $e$ of \S\ref{sec:perspective}
with $H=1$ and let $x_*$ minimize $f$ on $B_d$. Write $\eps$ locally for
a dyadic approximation from below within a factor of two of the requested
tolerance. Use the scale $n$ of \S\ref{sec:1} at this input.
At phase tolerance $\Delta$ put
\[
 F(x)=\EE e(x+\sigma Z),\qquad
 \sigma=\frac{\Delta}{256\lceil\sqrt d\rceil},\qquad Z\sim N(0,I_d).
\]
Jensen's inequality and the Lipschitz bound give $e\le F\le e+\Delta/32$.
The gradient has norm at most five and Lipschitz constant at most
$5/\sigma$ by moving one derivative onto the density.

\lead{A batch for the whole local ball}
At center $y$ use samples $e(y+\sigma Z)$. For
$\|x-y\|_2\le\sigma\sqrt{\log(2d)}$ weight each sample by
$R=\exp(\langle h,Z\rangle-\|h\|_2^2/2)$, $h=(x-y)/\sigma$, and for
the gradient also by $(Z-h)/\sigma$. Changing density proves the formulas,
and $\EE R^4=\exp(6\|h\|_2^2)\le(2d)^6$.
For $\|y\|_2\le16$ and $\Delta>\eps/8$, the unweighted factors and
their Lipschitz bounds on $\|Z\|_\infty\le n$ are below $n^{30}$.
The unwindowed fourth norms are also below $n^{30}$, using
$e(p)\le3(1+\|p\|_2)$ and the Gaussian moment bound in \S\ref{sec:7.3}.
The weighted second norms are below $n^{32}$ by Cauchy--Schwarz.
The upper clipping tail costs at most $n^{32}(n^6/n^{192000})^{1/2}
<n^{-30000}$. Thus the window, clipping, mesh and finite sampling
estimates of \S\ref{sec:7.3} apply with room to spare and give uniform
value and gradient errors at most $n^{-2000}$. Include a separate pool
at the current point in the same batch. Subgradients suffice by
\eqref{eq:ray}. One can use the same $M$ as in \S\ref{sec:high}.

\lead{A phase}
Use $\Delta=1/2,1/4,\ldots$ through the first $\Delta\le\eps/4$.
Start each phase at a feasible $x$ of original gap at most $2\Delta$
and set $v=0$. Initially $x=0$ works because the diameter in $D$ is one.
Let $l=\lfloor\log_2(2d)\rfloor$, $W_d=\lfloor\sqrt l\rfloor/2$.
Then $\log(2d)/32\le W_d^2\le\log(2d)$.
Choose the largest power of two $s\le1$ with $r=s^3\le\sigma W_d$
and put $\theta=s^2$. Thus $\sigma W_d/8<r\le\sigma W_d$.
At a step center the batch at $y=(1-\theta)x+\theta v$.
Minimize $F$ on $B(y,r)$ to error $n^{-1200}$ using that batch alone
by the projected-step estimate of \S\ref{sec:7.5}, with diameter bound
two, gradient cap six and projection error $n^{-2600}$.
For the returned $z$ and estimated gradient $g$,
\[
 g^\top(y-z)\ge r\|g\|_2-n^{-500}.
\]
Indeed if $u$ minimizes $g^\top u$ on the ball, test the segment from
$z$ to $u$ at fraction $n^{-600}$. Smoothness and the optimization
error give $g^\top(z-u)\le n^{-600}(1+10/\sigma)+2n^{-2000}<n^{-500}$.

If the estimated drop from $x$ to $z$ is at least $\theta\Delta/8$,
accept $x\leftarrow z$ and keep $v$. The true drop is at least
$\theta\Delta/10$. Otherwise keep $x$. While $F(x)-\min e>\Delta/2$,
compare the supporting plane at $z$ to convexity at $w=(1-\theta)x+\theta x_*$.
Replacing $\nabla F(z)$ by $g$ costs at most $(2\theta+r)n^{-2000}$
since $\|w-z\|_2\le2\theta+r$. The local inequality gives
\[
 F(x)-F(z)\ge\theta\big(F(x)-F(x_*)\big)+r\|g\|_2+
                \theta g^\top(x_*-v)-2n^{-500}.
\]
Since $F(x_*)\le\min e+\Delta/32$, rejection forces $g\ne0$ and
$\langle-g/\|g\|_2,x_*-v\rangle\ge r/\theta=s$.
Project $v-sg/\|g\|_2$ onto $B_d$ and round inward within $n^{-100}$.
The squared distance to $x_*$ decreases by at least $s^2=\theta$
before rounding, hence by at least $\theta/2$ afterwards. Leave $v$
unchanged for a zero gradient.

\lead{Counting and restarting}
The phase begins with $F(x)-\min e<3\Delta$ and $\|v-x_*\|_2^2\le1$.
Before reaching the target there are at most $30/\theta$ acceptances
and $2/\theta$ rejections. Run $\lceil40/\theta\rceil$ steps.
True smoothed values never increase on accurate paths, so the target
persists. Return $x$ radially to the ball, rounding inward within
$n^{-100}$. Its original gap is at most
$F(x)-\min e+n^{-100}<\Delta$. This is exactly the entry bound
$2(\Delta/2)$ for the next phase, which uses a new smoothing radius.

On accurate paths $e(x)\ge\|x\|_2$ keeps centers within 16.
Abort any out-of-range computation to zero. There are fewer than $n^4$
steps, so the sampling estimates of \S\ref{sec:7.3} give exceptional
probability below $n^{-80}$, small enough also for the expectation.
As $\theta\asymp(\Delta/b_d)^{2/3}$ the phase costs form a geometric
sum dominated by the last term. This gives
\[
 O\big((b_d/\eps)^{2/3}\big)
 =O\big(\sqrt d/(\log(2d))^{1/3}\big)
 \qquad\text{at requested accuracy }d^{-1/4}.
\]
Thus a universal $\Omega(\sqrt d)$ at equality would fail on the ball.

\section{What changes with a prescribed origin?}\label{sec:gauges}

Recall that $D=K-K$. Replacing $D$ by $D/2$ doubles the norm. Divide
the objective and tolerance by two for the upper bound and retain the
original lower subclass. More care is needed for an asymmetric gauge.
Fix $c\in\ri K$ and write $C=K-c$. If
$|f(x)-f(y)|\le\gamma_C(x-y)$ for \emph{all ordered pairs}, every
supporting slope $p$ at an interior $x$ has $|\langle p,u\rangle|\le1$
for $u\in C$. Indeed, apply the promise to $(x+\tau u,x)$ and
$(x,x-\tau u)$ for small $\tau>0$. Both displacements are $\tau u$,
and support at $x$ gives the two signs. Thus $h_D(p)\le2$.
Apply the supporting inequalities in both directions and use continuity
at the boundary. The resulting $2$-Lipschitz bound in $D$ suffices.
Conversely $\gamma_D\le\gamma_C$.

For the one-sided promise $f(x)-f(y)\le\gamma_C(x-y)$ or the norm with
ball $C\cap(-C)$, a center with $-C\subset H'C$ gives a
$(1+H')$-Lipschitz bound in $D$, since
$D\subset(1+H')(C\cap(-C))$. Polynomial $H'$ suffices for the same
exponent, with the degree fixed. The rounding center of \S\ref{sec:chart}
has this property. If the center is prescribed arbitrarily, the following
example explains why the normalization matters.

\begin{proposition}\label{prop:gauge}
For $d\ge2$ and $0<\eps<1$ there is no finite simultaneous upper bound
in terms of $d,\eps$ alone on width and depth for the one-sided promise
with arbitrary prescribed $c\in\ri K$. The same holds for the symmetric
core norm with ball $(K-c)\cap(c-K)$, even for a triangle times a cube.
\end{proposition}
\begin{proof}
Fix depth $T$ and width $Q\ge1$. Put
$k=\lceil\log_2(8(Q+1)(T+1))\rceil$ and $L_0=(T+1)k$.
Construct $2^{L_0}$ convex $1$-Lipschitz functions $g$ on $[0,1]$.
Start with an unresolved interval of length $l=1$, equal endpoint
heights zero and slope allowance $a=1$. Choose by a fair bit one of the
two children with fractional endpoints $[1/4,3/8]$ and $[5/8,3/4]$.
Assign both child endpoints the old height minus $al/5$ and join them
linearly to the corresponding old endpoints. Recurse in the child
with length $l/8$ and allowance $a/4$. The absolute slopes just fixed
are $4a/5$ and $8a/25$ in some order, negative on the left and positive
on the right. Both magnitudes are between $a/4$ and $a$, so each
insertion preserves convexity. After $L_0$ steps fill the last interval
with a V of slopes $\pm4^{-L_0}$ centered at its midpoint. Every point
outside this last interval has gap at least $32^{-L_0}/2$.

A batch determined by the first $(i-1)k$ bits hits the closed unresolved
interval after $ik$ bits with probability at most $Q2^{-k}$, because
the $2^k$ possibilities are disjoint. Expose $k$ bits per simulated batch
and use the V completion at that stage to answer it. Outside the closed
interval the exact value and a fixed one-sided choice of supporting
slope depend only on the exposed bits. Handle the output with the last
$k$ bits. A union bound costs at most $(TQ+1)2^{-k}\le1/8$.
With probability at least $7/8$ every reply agrees with the final
function and the output misses the final interval.

On the triangle $x,y\ge0$, $x+y\le1$, take
\[
 M=8\cdot32^{L_0},\qquad c=(1/(4M),1/(4M)),\qquad
 f(x,y)=M\big(g(x)-x-y\big).
\]
The center is fixed by $T,Q$ before a strategy is chosen. Use zero
dependence on the remaining coordinates in $[-1,1]^{d-2}$
and center them at zero. Each chosen supporting slope
$p=M(g'(x)-1,-1)$ has nonpositive components and
$h_{K-c}(p)\le3/4$, using a supporting slope for $g'$ at a kink.
The supporting inequality at the first argument proves the one-sided
condition, which also implies the symmetric core condition.
The minimum is $M(\min g-1)$ on the upper edge. Missing the final interval
in the first coordinate costs at least four. Exact univariate replies
suffice to simulate the queries to $f$, including both values and slopes.
Averaging over this finite family selects a fixed input defeating either
criterion for the randomized strategy. When only success is measurable,
average the indicators of failure at $\eps$.
\end{proof}

\section{Scope of the bounds}\label{sec:checks}

The logarithmic order remains undetermined even on the ball.
The smooth range $\alpha\ge3/2$ suffices for exponent $1/2$.

\lead{Formal verification}
Lean~4 verifies the basic chart, radial reduction, midpoint bound,
polar-section duality and conditional raw agreement at radius
$\eta w_Nt^2/128$. Given the stage tests, lift, feasible simulated
output and convolution hypotheses it proves a deterministic gap.
It also verifies finite averaging, growth of \eqref{eq:lower} and
a triangle obstruction under feasibility and measurability. There
the strategy precedes the origin. Section~\ref{sec:gauges} fixes the
origin first. The formal upper comparison uses
$L^{11/4}/\log^{1/4}(2+L)$.

Theorems~\ref{thm:main} and~\ref{thm:finite} are not formalized end
to end. The projection, Gaussian estimates, simultaneous adaptive event,
smooth kernel, larger radius, interior variant, curvature bounds,
estimated gradients in \S\ref{sec:boundary}, triangle products and
Euclidean solver remain analytic.

\lead{Finite checks}
The program tests geometry, raw transcripts, the regularized maximum,
matrix identities and the time law. Its illustrative trajectories
use a known optimum and fixed time.

\clearpage
\appendix
\section{The Euclidean high-accuracy algorithm}\label{app:frame}

The frame, the two minimizations that generate a cut, and most of the
measurement estimates below follow Peng and Wu~\cite[\S\S1--8]{PW}.
We retain much of the proof in the notation of~\cite[Appendix A]{PL}
so that the accuracy of individual observations can be checked here.
The change that saves rounds is in \S\S\ref{sec:5.2}--\ref{sec:6}.
We replace a fixed covariance reduction and a small scalar bias by a joint
draw of the shift and the covariance reduction. This changes both the
matrix estimate and the conditioning argument. Section~\ref{sec:7.4} gives the finite sampler. Symbols are local to this appendix. In
particular $D$ is a matrix and vector norms are Euclidean.

\begin{framebound}
For a convex Euclidean $1$-Lipschitz $f$ on the closed unit ball in
$\RR^d$, feasible values alone or interior supporting subgradients alone
give a randomized algorithm with expected gap at most $\eps$ and gap at
most $\eps$ with probability at least $0.99$. For $0<\eps<1$,
$L=\log(2d/\eps)$, the depth is
$O(\sqrt d\,L^{5/2})$ and the width and sequential work are
polynomial in $d,1/\eps$ in the arithmetic model of \S\ref{sec:model}.
The value implementation permits absolute errors at most $n^{-300000}$
in each relative input value, with $n$ defined below.
\end{framebound}

\lead{Tolerance convention}
Write $f_*=\min_{\|x\|\le1}f(x)$. In every computational formula from
here through \S\ref{sec:8}, $\varepsilon$ denotes the dyadic input
$\bar\varepsilon$ to the Euclidean algorithm, chosen from below within
a factor two of its requested tolerance. In the application of
\S\ref{sec:high} this input is exactly $\delta$. For either original
oracle, that application supplies the \emph{value rows} of the present
algorithm for the ball objective $g$.

\lead{Proof outline}
A Gaussian law is represented by its mean and a factor of its covariance.
The negative logarithm of the determinant prevents premature collapse
in directions that may matter later. Doubling the objective weight
successively concentrates the law. At each doubling, a local minimization
either improves the current pair or excludes a ball of predictions.
Sections~\ref{sec:2}--\ref{sec:4} bound the cost of these exclusions.
Sections~\ref{sec:5} and \ref{sec:6} control the total cost by a randomized
update using data available before each prediction. Section~\ref{sec:7}
gives the finite implementation. The observables and the order in which
they are used are summarized next.

\subsection{Scales and execution order}\label{sec:1}

Take the least positive integer $h_0$ with $h_0^4\ge65536+\lceil\log_2(2d/\varepsilon)\rceil$, and set
$\lambda=h_0^4$, $n=2^\lambda$, $D_0=\lceil\sqrt d\rceil$. Then $\lambda=\Theta(L)$ and
$2^{65536}(2d/\varepsilon)\le n\le(2^{65537}2d/\varepsilon)^2$. Indeed $h_0\ge17$ and
$(h_0/(h_0-1))^4\le(17/16)^4<2$. Integer doubling and comparisons suffice.

Use the following parameters. The time cap $T_0$ applies to one scalar
draw. The integer $T$ caps the number of iterations in a solve.

\begin{equation*}
\begin{aligned}
 H&=D_0\sqrt\lambda,& H_x&=\sqrt\lambda\,H,& r&=1/1024,&
 \theta&=r/(4H),\\
 N&=128\lambda,&\rho&=1/64,&\eta&=\rho/(4N^2)=2^{-22}\lambda^{-2},\\
 B&=2^{14}\sqrt\lambda,& T_0&=2^{16}\lambda,&a&=1/8,&\beta&=4096,\\
 N_{\rm acc}&=1024\lambda/\theta=2^{22}\lambda H,&
 T&=2^{70}\lambda H<n^4,& k_{\rm rep}&=16\lambda .
\end{aligned}
  \tag{A.1}\label{frame:1}
\end{equation*}

Here $a$ is the lower eigenvalue bound used before inversion. Write $u$ for a chart mean and $P$ for
its symmetric factor. Matrix norms are operator norms unless marked F. On pairs use the Euclidean and
Frobenius product metric. Write $\langle A,B\rangle=\operatorname{tr}(A^\top B)$ for matrices. Gaussian
innovations are independent standard normals unless sharing is specified.

The following notation separates changes of coordinates from the inverses used to price a cut.

\Needspace{16\baselineskip}
\begin{center}
\small\setlength{\tabcolsep}{3pt}
\renewcommand{\arraystretch}{1.35}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}X@{}}
\toprule
\textbf{Symbol} & \textbf{Meaning in \S\S\ref{sec:1}--\ref{sec:8}} \\
\midrule
$R$ & Physical factor of the current Gaussian law. It may be nonsymmetric. \\
$P$ & Symmetric positive chart factor. A recorded solution updates $R$ to $R\hat P$. \\
$D$, $R_0=D^{-1}$, $R_1=D_+^{-1}$ & Accumulated mean matrix and its inverses before and after adding
both displacements of the cut. \\
$G$, $\widehat G$ & True averaged curvature at the parent and its measured value. \\
$U=G^{-1}$ & Unshifted inverse in the ideal price and drift. \\
$V=(G+R_0)^{-1}$ & Shifted parent inverse in the trace and its derivative $Q$. The shifted child
inverse $V'=(G'+R_1)^{-1}$ enters only at settlement. \\
$K_j=(D+\widehat G^{-1})^{-1}$ & Measured metric shared by both minimizations of cut $j$. \\
\bottomrule
\end{tabularx}
\end{center}

Hats on $U,V$ mean substitution of $\widehat G$ for $G$ with the \emph{same} parent $R_0$. Local
Gaussian integration variables are specified separately.

There are $4\lambda$ doublings. At each doubling run one box solve. Try all guesses for its optimum
value in parallel with $k_{\rm rep}$ parallel repetitions per guess. The correct guess is used only in
the analysis.

\begin{enumerate}
\setlength{\itemsep}{.25em}
\item Each copy starts at $(0,I)$ in chart coordinates with empty cuts, $D=I$ and $(M,S)=(0,0)$. Initially
and after a cut use one auxiliary batch for curvature and price inputs. Test the lower guard and
then the covariance. Compute the measured price and common prediction metric. Only the analysis
updates the exact scalar of \S\ref{sec:5.3} after a lower-guard pass.
\item Predict by convex minimization, mix with the current iterate and use one ordinary batch for a local
minimization and comparison. Acceptance updates only the current iterate and acceptance count. Reuse
the prediction and price until a cut. Finish at $N_{\rm acc}$ acceptances.
\item On rejection form a separating direction and solve the second prediction problem. Update the cut data
and obtain a column $v$. Check the covariance budget. Draw a fresh private time \emph{after}
all replies and decisions for this iteration, and advance $(M,S)$.
\item Cap each copy at $T$ iterations including acceptances. Apply the terminal guards. Copies use
synchronized auxiliary and ordinary slots, with idle slots allowed. A fresh comparison batch selects
the best returned feasible pair across guesses and repetitions. Update the physical frame once.
\end{enumerate}

Return the projected final mean. Missing candidates use the chart fallback $(0,I)$. A failed physical
guard can terminate the algorithm with output $0$. Valid entries are analyzed conditionally on the
actual preceding history.

\subsection{Geometry for one solve per doubling}\label{sec:2}

A single Gaussian law plays two roles. It represents a candidate distribution of near-minimizers and
supplies the coordinates for the next optimization problem. A loss of control in a thin direction would
make later batches unreliable. We show that a spectral constraint on each relative factor keeps the
physical frame invertible, while a correction supported on its largest eigenvalues preserves the lower
curvature needed for prediction.

\subsubsection{The extension and the Gaussian objective}\label{sec:2.1}

Write $r_y=\max(1,\|y\|)$, $\pi y=y/r_y$ and
\[
 e(y)=r_y(2+f(\pi y)-f(0)),\quad
 \sigma=\mu=n^{-1},\qquad h(y)=\mathbb E e(y+\sigma Z)+\mu\|y\|^2/2 .
\]
The perspective $b(2+f(y/b)-f(0))$ is jointly convex on $b\ge r_y$ by weighting the base points in
proportion to their scaled masses. Increasing $b$ to $b'$ gains at least $b'-b$ in the multiplier and
loses at most $b\|y/b-y/b'\|\le b'-b$ from the argument. Partial minimization gives the convex function
$e$. It lies between $r_y$ and $3r_y$. For $r_y\le r_z$ use $r_y\|\pi y-\pi z\|\le\|y-z\|+r_z-r_y$ to
get Lipschitz constant 5. In particular
\[
 f(\pi y)-f_*\le e(y)-\min e,\qquad
 0\le\mathbb E e(y+\sigma Z)-e(y)\le5\sigma\sqrt d .
\]
Gaussian differentiation gives $\|\nabla^2 h\|\le6n$, $\|\nabla^3 h\|\le10n^2$ on unit directions. Keep
one bounded first directional difference quotient of $e$ and move the other derivatives to the
Gaussian. Their scores have first absolute moments bounded by $1/\sigma$ and $2/\sigma^2$ by the second
and fourth normal moments.

For inverse temperature $A$ put
\[
 \Phi_A(x,R)=A\mathbb E h(x+RW)-\log|\det R|,\qquad
 g_A=\Phi_A-\min\Phi_A
\]
with $R$ invertible. In the current frame $(x,R)$ let
\[
 F(y)=Ah(x+Ry),\quad \mathcal J(u,P)=\mathbb E F(u+PW),\quad
 J(u,P)=\mathcal J(u,P)-\log\det P,\quad P=P^\top\succ0 .
\]
These represent the law with frame $(x+Ru,RP)$. Every nonsingular Gaussian has such a representation by
taking the positive square root of its relative covariance. Right orthogonal factors preserve the law.
The objectives differ by a frame constant. Strict convexity from the quadratic, growth at infinity and
entropy divergence at singular factors give a unique optimum law.

Use coordinates at an unrestricted optimum. Stationarity gives the derivative of $\mathcal J$ at
$(0,I)$ as $(0,I)$. Its tangent implies
\[
 g_A\ge\Psi(P)=\operatorname{tr} P-d-\log\det P,\qquad
 \log\det P\le\sqrt{2dg_A}.
\]
The second bound sums the positive log eigenvalues using $e^t-1-t\ge t^2/2$ for $t\ge0$. At the same
law the gap after doubling is $2g_A+\log\det P$ minus the minimum of this expression over all laws. The
minimum is between $d(\log2-1)$ and 0 by minimizing $2(p-1-\log p)+\log p$ and testing the old optimum.
Also $g_A+\log\det P\ge-d$. Hence
\begin{equation*}
 g_{2A}\le 2g_A+\sqrt{2dg_A}+d(1-\log2),\qquad
 g_A\le g_{2A}+d.
  \tag{A.2}\label{frame:2}
\end{equation*}

Start at $A=n^{-3}$ with $(x,R)=(0,n^2 I)$, optimal for the quadratic and entropy alone. The other term
costs at most $n^{-3}[2+5(n^2+n^{-1})\sqrt d]<.001d$. Double through $A=n$. At gap $\le2d$ the physical
size obeys $\|x\|+\|R\|_F\le n^3$. Indeed comparison with $(0,I)$ costs at most $n[2+5(1+n^{-1})\sqrt
d+d/(2n)]<.01n^2$, and $\log p\le A\mu p^2/4+2\lambda$ by scalar maximization. Thus the square of the
size is at most $8n^4(.01n^2+2d+2d\lambda)<n^6$.

\subsubsection{Simultaneous entry invariants}\label{sec:2.2}

Write
\[
 \begin{gathered}
 c_0=1/16,\qquad C=1024D_0\sqrt\lambda,\qquad s=(16\sqrt\lambda)^{-1},\\
 \mathcal D=\{(u,P):\|u\|\le1280d\sqrt\lambda,\quad
 c_0 I\preceq P\preceq CI,\quad \|P\|_F^2\le80Cd\}.
 \end{gathered}
\]
The unscaled comparison point $(q,P_*)$ minimizes $J$ subject only to the spectral interval. We show it
lies in $\mathcal D$. Write $J_*=J(q,P_*)$. An accurate solve returns $(\hat u,\hat P)\in\mathcal D$
within $n^{-100}$ in objective of the box minimum. The next physical frame is $(x+R\hat u,R\hat P)$
using the old $R$ twice.

At each entry let $\Pi$ be the projector onto eigenvalues $\ge C/2$ of the preceding recorded factor,
initially zero. Define $\Gamma$ on that factor by a scalar ramp, zero through $C/2$, linear up to
$3C/4$, then one. Initially $\Gamma=0$. Put $g=\mathbb E\nabla F(W)$ and $M_0=\mathbb E\nabla^2 F(W)$.
On an accurate prefix the entering law has gap at most $d$, physical size at most $n^3$, $\|R^{-1}\|\le
n^2$, and
\begin{equation*}
 \|g\|\le 10/n,\qquad M_0+\Gamma\succeq (1-n^{-5})I,\qquad
 \operatorname{tr} M_0\le2.2d.
  \tag{A.3}\label{frame:3}
\end{equation*}
The first doubling has these properties. The quadratic contributes $2I$, and one Gaussian integration
by parts against the remaining gradient bounded by $10/n$ gives trace at most $10\sqrt d/n$ for that
part. With the physical guards the Hessian Frobenius norm of $F$, also after adding any unit PSD
quadratic, is $\le n^9$ and the third derivative bound is $n^{13}$. The value and gradient have bounds
$n^8(1+\|y\|^2)$ and $n^8(1+\|y\|)$ from the extension. On $\mathcal D$ we may use $n^{30}$ for the
absolute value, gradient norm and Hessian norm of $J$ by the chain rule, $\mathbb E\|W\|^2=d$ and
$P^{-1}\preceq16I$.

We need a second inductive assertion to control the size of the comparison point. At an entry,
\emph{every} law of gap $g'$ represented by $(u,P)$ satisfies
\begin{equation*}
 W_*(u,P)=\operatorname{tr}P+s\|u\|\le40(d+g').
  \tag{A.4}\label{frame:4}
\end{equation*}
First bound $W_\Pi=\operatorname{tr}(\Pi P)+s\|\Pi u\|$. It vanishes at the first entry. Otherwise
represent the same law by $(u',Q')$ in the preceding frame. Then $u=\hat P^{-1}(u'-\hat u)$ and $P=\hat
P^{-1}Q'O$ for an orthogonal $O$. In an eigenbasis of $Q'$ each diagonal entry of $O\Pi\hat P^{-1}$ is
bounded in absolute value by $2/C$. By the preceding \eqref{frame:4}, the reverse inequality in
\eqref{frame:2} and the preceding output gap $\le d$,
\begin{equation*}
 W_\Pi\le (2/C)[W_*(u',Q')+s\|\hat u\|]\le (80/C)(g'+4d).
  \tag{A.5}\label{frame:5}
\end{equation*}

Take a unit $v$ along $u$, arbitrary at zero. For $0\le t\le s$, let $M_t=\mathbb E\nabla^2F(W+tv)$. On
$|v^\top W|\le10\sqrt\lambda$ the density ratio is between $1/2$ and $2$. On the complement use $n^9$
times the two tail probabilities, each $\le2\exp(-(10\sqrt\lambda-s)^2/2)$. Thus
\[
 M_0/2-n^{-20}I\preceq M_t\preceq2M_0+n^{-20}I,\qquad
 \operatorname{tr}M_t\le5d.
\]
The derivative of $\mathcal J$ at $(sv,I)$ is $(g+\int_0^s M_t v\,dt,M_s)$ by Gaussian integration by
parts. Its value there is at least $\mathcal J(0,I)+sg^\top v$. Use this tangent, $\Gamma\preceq\Pi$,
$\|\Pi u\|^2/\|u\|\le\|\Pi u\|$ for $u\ne0$, and $\log p\le p/4+\log4-1$. Before entropy the
coefficients of $s\|u\|$ and $\operatorname{tr}P$ are at least $.49$ after absorbing $\|g\|$ and small
spectral errors. Subtractions for the base and shift are bounded by $5d+5ds^2$. Consequently
\[
 g'\ge J(u,P)-J(0,I)\ge W_*(u,P)/5-W_\Pi/2-7d .
\]
Substituting \eqref{frame:5} proves \eqref{frame:4} since $5g'+35d+(200/C)(g'+4d)\le40(d+g')$.

The spectral optimum has gap $\le d$ by comparison with $(0,I)$. Now \eqref{frame:4} gives the mean radius
and $\|P_*\|_F^2\le C\operatorname{tr}P_*\le80Cd$. Interpolate from $(0,I)$ toward the unrestricted
optimum by fraction $15/16$, then clip eigenvalues above $C$. The floor is respected. The trace before
clipping is $\le40d$ by \eqref{frame:4}. Decreasing this covariance lowers the expectation by conditional
Jensen after adding independent Gaussian noise. The entropy loss is at most $40d/C$ by $\log(p/C)\le
p/C$. Thus an accurate output has
\[
 g_{\rm out}\le d/16+40d/C+n^{-100}<.08d .
\]
The next entry has gap $\le(.16+.4+1-\log2)d<d$ by \eqref{frame:2}.

\subsubsection{Transfer of stationarity}\label{sec:2.3}

At the spectral optimum the mean derivative vanishes. Write $\operatorname{sym} M=(M+M^\top)/2$ and
$L_*=\mathbb E\nabla^2 F(q+P_*W)$. The symmetric factor gradient is
$\operatorname{sym}(L_*P_*)-P_*^{-1}=Z_- - Z_+$, where the PSD parts are supported on floor and
ceiling, respectively. Indeed $P_*$ minimizes this linear functional on the interval. In an eigenbasis
of the functional every positive direction must attain the floor and every negative direction the
ceiling. A PSD constraint tight on a unit vector annihilates it after shifting by the corresponding
endpoint. In a $P_*$ basis multiply entries by $2p_i p_j/(p_i+p_j)$ to get
\[
 P_*L_*P_*=I+E-D_+,\quad E=c_0 Z_-,\quad D_+=CZ_+\preceq\Pi_+,
 \quad 15\operatorname{tr}E+(1-1/C)\operatorname{tr}D_+\le d.
\]
Here $\Pi_+$ projects onto the ideal ceiling. The last inequality is the tangent of $J$ tested at
$(0,I)$, and the upper bound on $D_+$ uses positivity. Thus $P_*L_*P_*\succeq I-\Pi_+$. The physical
Hessian multiplied by $A$ is bounded by $6n^2I$. Apply these inequalities to $z=(RP_*)^{-1}y$ to get
$\|(I-\Pi_+)z\|\le\sqrt6\,n\|y\|$. The other component is bounded by $\|R^{-1}\|\|y\|/C$.

The strong convexity modulus in the product metric is at least $A\mu/\|R^{-1}\|^2\ge n^{-8}$. Thus the
recorded pair is within $\delta=n^{-45}$ of the ideal pair and the inverse factor changes by
$\le256\delta$. In particular $\|(R\hat P)^{-1}\|\le\sqrt6\,n+n^2/C+256\delta n^2<n^2$. The size bound
applies also to the output.

On the spectral subspace of $\hat P$ below $3C/4$, the projection of any ideal ceiling vector has norm
at most $4\delta/C$ times its length, by applying $C I-\hat P$ to that vector. If $P_h$ denotes the
recorded projection at or above $3C/4$, then $\|\Pi_+y\|\le\|P_h y\|+(4\delta/C)\|y\|$ by taking
adjoints. Squaring gives $I-D_++\Gamma_{\rm new}\succeq(1-10\delta/C)I$.

After doubling, the ideal gradient and matrix are $0$ and $2P_*L_*P_*$. Transferring the arguments
costs at most $\delta(1+\|W\|)$ in distance. The matrix error is bounded by $2C^2 n^{13}\delta(1+\sqrt
d)+4Cn^9\delta$, and the gradient error by $2Cn^9\delta(1+\sqrt d)+2\delta n^8(1+\|q\|+\|P_*\|_F)$.
Both are below $n^{-10}$. The trace bound follows from $2(1+1/15)<2.2$ and the spectral lower bound
follows since $I-D_+\succeq0$. This proves \eqref{frame:3} and completes the induction.

For auxiliary measurements alone define
\[
 F^\sharp(y)=F(y)+y^\top\Gamma y/2,\qquad g_f=\nabla F^\sharp,\qquad
 H_f=\nabla^2 F^\sharp,\qquad H_0=\mathbb E H_f(W).
\]
Equations \eqref{frame:3}--\eqref{frame:5} give $\|\Pi q\|\le400d/(Cs)\le6.25\sqrt d$ and $\log\det P_*\le
d\log80$ by the arithmetic-geometric mean inequality. Jensen and $J_*\le J(0,I)$ yield
\begin{equation*}
 H_0\succeq I/2,\quad \operatorname{tr}H_0\le4d,\quad
 F^\sharp(q)-\mathbb E F^\sharp(W)\le(\log80+6.25^2/2)d<24d .
  \tag{A.6}\label{frame:6}
\end{equation*}
The target and ordinary minimizations always use the uncorrected objective.

\subsection{Turning a failed local solve into a cut}\label{sec:3}

Within one doubling the objective is fixed. We mix the current pair with a prediction of its
constrained optimum. If this fails to decrease the objective at the prescribed rate, convexity excludes
a whole ball of predictions. The normalization below makes that ball have constant radius, independent
of the physical frame.

Let $\mathsf L(X,Y)=(H_xX,HY)$, $K_0=\mathsf L^{-1}\mathcal D$, $z_*=(X_*,Y_*)=\mathsf L^{-1}(q,P_*)$.
In particular
\[
 \|z_*\|\le n^3,\qquad \|Y_*\|_F^2\le80Cd/H^2.
\]
In chart coordinates use the norm $\|(u,P)\|_{\rm loc}^2=\|u\|^2/\lambda+\|P\|_F^2$. Thus $\|\mathsf L
z\|_{\rm loc}=H\|z\|$. Try upper endpoints on a grid of spacing $n^{-500}$ over $[-n^{40},n^{40}]$. Fix
one with $J_*\le b\le J_*+n^{-500}$.

Write $z_c\in\mathcal D$ for the current unscaled pair. A price vector $c$ and a feasible prediction
$m\in K_0$ have been computed. Form
\[
 y=(1-\theta)z_c+\theta\mathsf Lm .
\]
Obtain one batch centered at $y$ together with a value batch at $z_c$. Minimize $J$ on $\mathcal
D\cap\{z:\|z-y\|_{\rm loc}\le r\}$ to objective error $n^{-1200}$. Write $z$ for this feasible answer.
Section~\ref{sec:7} gives value and gradient errors at most $n^{-2000}$ throughout the local region.
Accept $z$ if
\[
 \widehat J(z)\le (1-\theta)\widehat J(z_c)+\theta b+n^{-400}.
\]
After $N_{\rm acc}$ acceptances the gap from $J_*$ is at most $d
e^{-1024\lambda}+n^{-500}+(n^{-400}+2n^{-2000})/\theta<n^{-350}$. Here $\theta>n^{-4}$ and the starting
gap is at most $d$.

Test the reported gradient norm against $n^{40}$ before any projected step and before using a
separating direction. Abort on excess. On rejection keep $z_c$. With $\hat g=\widehat{\nabla J}(z)$,
form a closed convex set in normalized coordinates.
\begin{equation*}
 \mathcal C=\{z_0\in K_0:
 \hat g^\top[(1-\theta)z_c+\theta\mathsf L z_0-z]\le-n^{-400}/3\}.
  \tag{A.7}\label{frame:7}
\end{equation*}
Convexity and rejection put $z_*$ in this halfspace with slack at least $n^{-400}/3$. Every local
feasible $z'$ satisfies $\hat g^\top(z'-z)\ge -n^{-500}$ by Taylor testing the segment at fraction
$n^{-600}$, using the $n^{30}$ Hessian bound and diameter below $n^4$. Any $z_0\in K_0$ with
$\|z_0-m\|\le3$ would put the mixture in that local ball, contrary to \eqref{frame:7} if $z_0\in\mathcal
C$. Therefore the exact projection of $m$ on $\mathcal C$ is at distance $>3$. The unit vector toward
it pairs to at least 3 with every displacement to $\mathcal C$, by differentiating the squared distance
on feasible segments. Compute the projection to distance $n^{-100}$ and verify feasibility and distance
$\ge2.5$ from $m$ before normalizing, aborting otherwise. Round the normalized direction inward to
total error $\le n^{-80}$. Since the diameter is below $n^4$, the recorded direction $e_j$ satisfies
\[
 \|e_j\|\le1,\qquad s_j(z)=e_j^\top(z-m),\qquad s_j(z_*)\ge2 .
\]
Append the constraint $s_j\ge1$ only to the prediction problem. Every such constraint has slack at
least 1 at the same point. The local solve itself always uses the original box. Inconsistent guesses
may abort on a failed feasibility or arithmetic guard.

\subsection{Two minimizations per cut}\label{sec:4}

Index by cuts and write $m_j$ for the prediction that failed. We call $c_j$ a price because it is
subtracted from the unknown target in the pairing in \eqref{frame:8}. Prices $c_j$ may be arbitrary
recorded vectors of norm at most $n^{1500}$ given before the corresponding prediction. We prove the
following bound for every prefix of $j\le T$ cuts.
\begin{equation*}
 \frac{j}{2}\le 1+\beta\left(\frac{\|Y_*\|_F^2}{2}
                     +\sum_{i\le j}v_i^\top(X_*-c_i)\right).
  \tag{A.8}\label{frame:8}
\end{equation*}
This is a signed bound. A given cut can have a negative pairing.

\subsubsection{The update}\label{sec:4.1}

Initialize $D=I$ on the mean space, $K=K_0$. Each old cut has fixed slack $\omega_i\ge1$ at its second solution and an accumulated
$t_i\ge0$. Here $x_+=\max(x,0)$. Set
\[
 \phi_i(s,t)=\frac{[(4\omega_i-s)_+^2-t]_+}{16\omega_i^2},\qquad
 A_j(z)=\frac{\beta}2\|Y\|_F^2+\frac{n^{-10}}2\|X\|^2+
 \beta\sum_{i<j}v_i^\top(X-c_i)+\sum_{i<j}\phi_i(s_i(z),t_i).
\]
At each parent the auxiliary measurements of \S\ref{sec:5} give a symmetric rational matrix $\widehat
G\succeq I/8$ on passing the guard. Define
\[
 K_j=(D+\widehat G^{-1})^{-1},\qquad D^{-1}/9\preceq K_j\preceq D^{-1}.
\]
Here $D\succeq I$ throughout. These inequalities follow by inversion from $D\preceq D+\widehat
G^{-1}\preceq9D$. Both problems at this cut use the \emph{same} $K_j$ from before the cut. To avoid
confusion, $K$ denotes the current feasible set and $K_j$ a matrix. For $\ell=u^\top K_j u$,
$b_u=\sqrt{1+\ell}$ set
\begin{equation*}
 h_j(u)=b_u-1-\log((1+b_u)/2),\qquad
 \nabla h_j(u)=K_j u/(1+b_u).
  \tag{A.9}\label{frame:9}
\end{equation*}
In whitened coordinates the tangential and radial Hessian eigenvalues are $1/(1+b_u)$ and
$1/[b_u(1+b_u)]$. Thus it is convex with gradient norm and Lipschitz constant at most one since
$K_j\preceq I$.

Predict by minimizing $A_j(z)+\beta h_j(X-c_j)$ over $K$. Given a cut at its recorded minimizer $m$,
put $K'=K\cap\{s_j\ge1\}$. Minimize the same objective on $K'$ with two changes.

\begin{itemize}
\setlength{\itemsep}{.25em}
\item For each old cut put $r_i=4\omega_i-s_i(m)$ and $x_i=s_i(z)-s_i(m)$. Replace its term by zero when
$r_i\le0$. Otherwise put $b_i=(r_i^2-t_i)/(2r_i)$ and use
\[
 \frac{[(r_i-x_i)_+^2-(r_i-b_i)^2]_+}{16\omega_i^2}.
\]
\item Add $-(3/8)\log s_j(z)$.
\end{itemize}

These are convex functions. One can check $2r_i x_i<r_i^2-t_i$ before evaluating an active branch.
Write $z'$ for the result, $p_j=z'-m$, $u_0=m_X-c_j$ and $u=z'_X-c_j$. Set
\[
 v_j=\nabla h_j(u),\quad D_+=D+2u_0u_0^\top+2uu^\top,\quad
 \omega_j=s_j(z'),\quad t_j=0.
\]
Increase every old $t_i$ by $(e_i^\top p_j)^2$. Store $D_+$ and $K'$. The two endpoints of $p_j$ belong
to the same iteration.

\subsubsection{Why the cost is logarithmic at both endpoints}\label{sec:4.2}

First use exact minimizers. For fixed recorded $m$, the exact second minimizer minimizes the
\emph{updated} $A_{j+1}$ over $K'$. Indeed, freeze the updated $t_i$ at this answer. At $x=x_i(z')$ the
old frozen term is active when $(r_i-x)_+^2>t_i+x^2$. For $r_i>0$ this is exactly $x<b_i$ since $b_i\le
r_i/2$. Its slope with the new $t_i$ held fixed is $-2(r_i-x)/(16\omega_i^2)$ there. At equality the
subgradient interval also agrees with the replacement. When $r_i\le0$ the frozen term has zero among
its subgradients. The new slack term has slope $-3/(8\omega_j)$ and the smooth penalty contributes $\beta
v_j$. Thus every feasible directional derivative of the updated objective is at least the corresponding
derivative of the minimized second objective. This proves the assertion, including ties.

For any slope $b$ in the subdifferential in $s$,
\begin{equation*}
 \phi_i(s+x,t+x^2)\ge\phi_i(s,t)+bx .
  \tag{A.10}\label{frame:10}
\end{equation*}
On the active quadratic branch expand until $x$ reaches $4\omega_i-s$. Beyond this point the right side is
nonpositive. The zero branch and convex combinations prove the rest. The new term contributes $9/16$.
Use \eqref{frame:10} in the direction $p_j$ together with the first minimizer's nonnegative directional
derivative, keeping the factor quadratic remainder. With the respective feasible sets,
\[
 \min A_{j+1}-\min A_j\ \ge\
 9/16+\beta\|(p_j)_Y\|_F^2/2+
 \beta[\nabla h_j(u)^\top u-\nabla h_j(u_0)^\top(u-u_0)] .
\]
Convexity bounds the bracket below by
\[
 h_j(u_0)+\nabla h_j(u)^\top u-h_j(u)
 =h_j(u_0)+\log((1+b_u)/2).
\]
For $b\ge1$, $b-1\ge2\log((1+b)/2)$. The arithmetic-geometric mean inequality gives
$\log((1+\sqrt{1+\ell})/2)\ge\tfrac14\log(1+\ell)$. For $x$ equal to $u$ or $u_0$, concavity of $\log$
and the metric comparison give
\[
 \tfrac14\log(1+x^\top K_j x)\ge\tfrac1{72}\log(1+2x^\top D^{-1}x).
\]
The change in $\log\det D$ is at most the sum of the two logarithms on the right before dividing by 72.
Indeed each rank-one addition contributes $\log(1+2x^\top D_{\rm before}^{-1}x)$ by factoring out the
old square root and diagonalizing a rank-one matrix. The second inverse only decreases. Thus
$\beta/72>18$ pays at least $18\Delta\log\det D$. The covariance estimate will come from \S\ref{sec:5.3}.

\subsubsection{Upper comparison and numerical slack}\label{sec:4.3}

At a prefix end $t_i=\sum_{h>i}(e_i^\top p_h)^2$, $e_i^\top p_i=\omega_i$. On the feasible set $\phi_i\le1$.
If it is positive then $t_i<16\omega_i^2$. In reverse order, inverse Cauchy--Schwarz gives
\[
 p_i^\top(I+\sum_{h>i}p_hp_h^\top)^{-1}p_i\ge \omega_i^2/(1+t_i)\ge1/17
\]
for each such term. Since $18\log(1+1/17)>1$, their sum is at most $18\log\det(I+\sum p_ip_i^\top)$. By
a block Schur complement this is at most
\[
 18\log\det D_{\rm end}+18\sum_i\|(p_i)_Y\|_F^2 .
\]
Indeed $(p_i)_X=u-u_0$, so the mean block is bounded by $D_{\rm end}$, and $\log(1+t)\le t$ pays the
other block. Compare the lower bound summed from a nonnegative initial minimum to the final objective
at $z_*$. These determinant and factor terms cancel in the required direction, and
$n^{-10}\|X_*\|^2/2<1$.

For finite computations take both answers feasible within $\delta=n^{-10000}$ of their own exact
minimizers. Objective error $n^{-21000}$ suffices by $n^{-10}$ strong convexity. Define the second
problem at the \emph{recorded} $m$. Use exact rational $D,\omega_i,t_i$ on recorded data and keep each $v_i$
defined by \eqref{frame:9} on these data, evaluating its square root as needed. The determinant bounds use
the recorded metric, with no perturbation of the minimizers between different metrics.

Here are explicit perturbation bounds. All feasible points have norm below $n^4$, $\omega_i\in[1,4n^4]$,
$t_i\le n^{15}$, and the actual slack functions on the base are $n^{50}$-Lipschitz in arguments and
stored parameters on these ranges by their formulas. The replacement slopes on the base are bounded by
$n^{30}$ even at a very small $r_i$, since only the active quadratic has nonzero slope. Moving the
exact second minimizer by $\delta$ changes $v_j$ by at most $\delta$ and the updated objective
uniformly by at most $n^{1600}\delta$ including the price constant and all old terms. Its value at the
recorded point therefore exceeds the updated minimum by at most $3n^{1600}\delta$. For the first
optimality inequality let $\bar m$ be the exact first minimizer and use $\bar p=z'-\bar m$ with the
recorded $z'$. Both endpoints lie in the old feasible set. Apply \eqref{frame:10} at $\bar m$ in the
direction $\bar p$ with the temporary increment $(e_i^\top\bar p)^2$. This avoids comparing
subgradients across a change of branch. Since $\|\bar p-p_j\|\le\delta$, replacing each temporary
increment by $(e_i^\top p_j)^2$ changes it by at most $4n^4\delta$. The change in the summed slack
bounds is at most $n^{80}\delta$. Replacing $u_0$ and the factor displacement in the lower bound costs
at most $n^{80}\delta$ by \eqref{frame:9}. Thus $9/16$ still leaves $1/2$ per cut. This proves
\eqref{frame:8} for the implemented procedure without any stability assumption on the active branches.

\subsection{The Gaussian experiment for a fixed objective}\label{sec:5}

The signed sum in \eqref{frame:8} would be useful if its individual terms could be predicted before the
cuts were known. We construct a nonnegative potential whose expected change after each cut
cancels the corresponding term. It has three parts. A tangent inequality introduces the unknown
minimizer, a squared interpolation residual detects loss of curvature, and an exponential trace
controls the covariance spent so far. The last two parts can be evaluated in the analysis without
knowing the minimizer.

The auxiliary state changes only on cuts. At the root $M=0,S=0$. For $0\le t\le1$ define
\[
 C_t=I-t^2 S,\quad
 \mathcal A_t h=\mathbb E h(tM+C_t^{1/2}Z),\qquad
 \mathcal U_t h(v)=\mathbb E h(tv+\sqrt{1-t^2}\,Z).
\]
The invariant is $0\preceq S\preceq I/2$. In particular $C_1^{-1/2}$ is bounded. A Gaussian sum gives
$\mathcal A_1\mathcal U_t=\mathcal A_t$.

\subsubsection{Signed interpolation, positive curvature and the tangent}\label{sec:5.1}

For $i=1,\ldots,N$ put
\[
 \tau_i=\rho i^2/N^2,\quad
 l_i=\prod_{j\ne i}\frac{j^2}{j^2-i^2}
 =(-1)^{i-1}\frac{2(N!)^2}{(N-i)!(N+i)!},\quad
 b_i=|l_i|,\quad \gamma_i=b_i/(4i^2).
\]
These are new indices unrelated to the cuts. Factor $j^2-i^2$ to obtain the formula. Lagrange
interpolation gives $\sum l_i p(\tau_i)=p(0)$ for degree $<N$, by matching at $N$ distinct nodes. Also
$b_i\le2$, $\sum\gamma_i\le1$ by $\sum_{i\ge1}i^{-2}\le2$, and $\gamma_i\tau_i=\eta b_i$.

Let
\begin{equation*}
 G=\sum_i b_i\mathcal A_{\tau_i}H_f,\quad
 R_f(v)=H_0-\sum_i l_i\mathcal U_{\tau_i}H_f(v),\quad
 \psi(v)=\|R_f(v)\|_F^2,\quad \mathcal E=\mathcal A_1\psi .
  \tag{A.11}\label{frame:11}
\end{equation*}
$G$ is PSD. At every state and unit $x$, positivity and Cauchy--Schwarz give
\begin{equation*}
 1/2\le x^\top H_0x\le x^\top Gx+\sqrt{\mathcal E}.
  \tag{A.12}\label{frame:12}
\end{equation*}
In particular if an estimate of the smallest eigenvalue with error $\le1/32$ is below $1/4$, then
$\mathcal E>1/32$. Otherwise $G\succeq I/8$.

The uniform bound is $\|\psi\|_\infty\le n^{22}$. At the root
\begin{equation*}
 \mathcal E_{\rm root}\le (2N)^2\rho^{2N} n^{18}<n^{-1000}.
  \tag{A.13}\label{frame:13}
\end{equation*}
Here are details of the analytic cancellation. Expand $\exp(z^\top v-\|z\|^2/2)$ in monomials
$z^\alpha/\sqrt{\alpha!}$ for real $z$. Its coefficient functions are orthonormal for standard Gaussian
measure since the integral of the product of two generating functions is $\exp(z^\top z')$. They span
all polynomials by their leading terms. For completeness, a square-integrable function orthogonal to
them has zero Gaussian-weighted exponential transform by its power series, justified on complex compact
sets by Cauchy--Schwarz against Gaussian exponential moments. Evaluating on imaginary arguments gives
the zero Fourier transform of an integrable density. Convolution with every centered Gaussian is then
zero by the explicit Gaussian Fourier integral and Fubini. Testing against continuous compactly
supported functions and taking the variance to zero proves the density vanishes. Averaging the
generating function by $\mathcal U_t$ replaces $z$ by $tz$, so degree $j$ receives multiplier $t^j$.
The constant cancels in \eqref{frame:11}, degrees 1 through $N-1$ vanish, and all remaining multipliers
have magnitude at most $2N\rho^N$. Sum squares over matrix entries and use $\|H_f\|_F\le n^9$ to get
\eqref{frame:13}. The algorithm does not compute these coefficients.

Write $d_f(y)=g_f(y)^\top y-F^\sharp(y)$. Define the tangent potential using the unknown $q$ only for
analysis.
\[
 \mathcal L=\sum_i\gamma_i[F^\sharp(q)+\mathcal A_{\tau_i}(d_f-g_f^\top q)],
 \qquad
 b_0=\sum_i\gamma_i\tau_i\,\mathcal A_{\tau_i}[H_f(y)y].
\]
Each bracket is nonnegative by convexity. At the root, $\mathbb E d_f(W)=\operatorname{tr}H_0-\mathbb E
F^\sharp(W)$ by integration by parts. Equations \eqref{frame:3}, \eqref{frame:6} and
$\|q\|\le1280d\sqrt\lambda$ give $\mathcal L_{\rm root}\le29d$. Differentiating at fixed $S$ gives
\begin{equation*}
 \nabla_M\mathcal L=b_0-\eta Gq,\qquad
 b_E:=\nabla_M\mathcal E=\mathbb E[C_1^{-1/2} Z\,\psi(M+C_1^{1/2}Z)] .
  \tag{A.14}\label{frame:14}
\end{equation*}
The first identity uses $\nabla d_f(y)=H_f(y)y$. The second differentiates the outer Gaussian density.
Section~\ref{sec:7} estimates $b_0,b_E,G$ and $\nabla_M G$ without $q$.

\subsubsection{A positive random time for the Gaussian derivative}\label{sec:5.2}

Suppose $w$ is fixed, $\|Bw\|\le9$ and $S+T_0ww^\top\preceq I/2$.
Write $A=\mathcal A_t h$ with $S,M$ fixed at the parent. We seek a
positive law giving $A+w^\top\nabla_M A$ in expectation, up to an
inverse polynomial error. For a fixed covariance reduction $ww^\top$
the formal shift density is $(1+z)\varphi_1(z)$, where $\varphi_s$
denotes the centered normal density of variance $s$. The negative
part is substantial. Reducing the coefficient of $z$ makes it easier
to use positive quadrature, at the price of proportionally less
progress per cut~\cite[\S5.2]{PW}.

Our shift is a deterministic function of a random time $s$. Set
\begin{equation*}
 M'=M+(2-s/2)w,\qquad S'=S+sww^\top,\qquad
 p(s)=\frac4{s^2}\varphi_s(2-s/2),\quad s>0 .
 \tag{A.15a}\label{frame:time}
\end{equation*}
To see the choice of constants, consider the first-passage density
$k_x(s)=(2-x)\varphi_s(2-x-s/2)/s$ for Brownian motion started at $x<2$
with drift $1/2$ hitting level 2. Applying the desired operator to the
starting point gives $(1+\partial_x)k_x|_{x=0}=(2/s)k_0=p$, which
is positive. We use $p$ conditioned on $s\le T_0$ and prove the integral
identity directly.

\begin{lemma}[Random time]\label{lem:time}
The density $p$ has mass one and mean two. For $0\le t\le1$ put
\[
 a_s(y)=\EE h\big(t(M+yw)+(I-t^2(S+sww^\top))^{1/2}Z\big),
 \qquad 0\le s\le T_0 .
\]
If $\|a_{T_0}(\sqrt{T_0}Z_1)\|_{L^2}\le n^{800}$ for a scalar
standard normal $Z_1$ and $h$ has polynomial growth, then
\begin{equation*}
 \left|\EE_{s\mid s\le T_0} a_s(2-s/2)-A-w^\top\nabla_M A\right|
 \le n^{-1100}.
 \tag{A.15}\label{frame:15}
\end{equation*}
\end{lemma}
\begin{proof}
For $a>0,b\ge0$ use the elementary integral
\[
 I(a,b)=\int_0^\infty e^{-(a^2u^2+b^2/u^2)/2}\,du
       =\sqrt{\pi/2}\,a^{-1}e^{-ab}.
\]
For $b>0$ substitute $v=au-b/u$. The odd part of $du/dv$ integrates
to zero and its even part is $1/(2a)$. The case $b=0$ follows by
continuity. Differentiation in $a$ shows that insertion of $u^2$
multiplies the integral by $a^{-2}+b/a$. Substitution $s=u^{-2}$
now gives
\[
 \int_0^\infty e^{\theta s}p(s)\,ds=(1/2+\ell)e^{1-2\ell},
 \qquad \ell=\sqrt{1/4-2\theta},\quad \theta<1/8 .
\]
At zero the first two moments are 2 and 8.

Write $T'=T_0$ and $c=2-T'/2$. Completing the covariance with an
independent normal gives $a_s(y)=\EE a_{T'}(y+\sqrt{T'-s}\,Z_1)$.
The unnormalized density of the argument after this completion,
relative to $\varphi_{T'}$, is
\[
 R(z)=\int_0^{T'}p(s)
     \frac{\varphi_{T'-s}(z-2+s/2)}{\varphi_{T'}(z)}\,ds
 =\begin{cases}
 1+z/T',&z\ge c,\\
 (4-z)e^{-4(c-z)/T'}/T',&z<c .
 \end{cases}
\]
Indeed $u=\sqrt{(T'-s)/s}$ turns the integral into
\[
 \frac8{\sqrt{2\pi T'}\,T'}\int_0^\infty(1+u^2)
  \exp\!\left(-\frac{(2u+(c-z)/u)^2}{2T'}\right)\,du .
\]
Apply $I$ and its second moment formula. The completed and signed densities differ
only below $c\le-0.49T'$, where the absolute error in the ratio is at
most $3(1+|z|/T')$. Multiply the $L^4(\varphi_{T'})$ norm of this bound
by the fourth root of the tail probability to get an $L^2$ error
at most $10e^{-T'/34}<n^{-2600}$. This also bounds the missing mass. Normalizing changes
the last error to at most $5n^{-2600}$. Finally
\[
 \int a_{T'}(z)(1+z/T')\varphi_{T'}(z)\,dz=A+w^\top\nabla_M A
\]
by addition of Gaussian covariances and differentiation of the shift
density. Cauchy--Schwarz proves the claim.
\end{proof}

We apply this lemma to $\mathcal L,n^{30}\mathcal E$ and the linear
curvature term below, separately or in a fixed weighted sum. For
$\mathcal E$ the integrand is the fixed function $\psi$ at $t=1$.
For the tangent term $\|q\|<n^3$ and the integrand has at most
quadratic growth. Throughout a run $\|M\|\le n^6$, $T_0<n$,
$\|H_f\|_F\le n^9$, $\psi\le n^{22}$ and the old matrix coefficient
has norm below $n^{470}$ by \S\ref{sec:7.4}. These bounds, the
Gaussian fourth moment and $2N<n$ give the required $n^{800}$ bound.
The expectation identity is conditional on the actual parent. No
Gaussian marginal law for the sequence of states is required.

\subsubsection{One trace for both the direction and the random time}\label{sec:5.3}

The new curvature $G'$ and the time $s$ depend on the same draw.
A long time can exhaust much of the covariance budget, so inserting
$s$ into a small-increment estimate would be invalid. Convexity of
the trace exponential lets us separate the random excess above a fixed
budget from the change of inverse. Only the first part is estimated
in expectation.

The prediction metric connects the two endpoint updates of $D$ with the covariance charge. Set
$R_0=D^{-1}$ and $R_1=D_+^{-1}$ as in the table in \S\ref{sec:1}. Both act in the mean coordinates. At
a usable parent put
\[
 \begin{gathered}
 U=G^{-1},\qquad V=(G+R_0)^{-1},\qquad \zeta=2^{-10},\qquad \xi=\zeta/32,\\
 \chi=\xi/16=2^{-19},\quad
 A_e=\chi B^2 S-\zeta V,\quad P_e=\exp(A_e),\quad
 Q=\zeta V P_e V,\quad \mathcal M=\operatorname{tr}P_e .
 \end{gathered}
\]
Let $w$ be the recorded column and $W_b=B^2ww^\top$. Put
$Y=\chi(s-16)W_b$. Before a child passes its guard, use the value
\begin{equation*}
 \mathcal M'_{\rm pend}=
 \frac{\mathcal M+\operatorname{tr}\exp(A_e+2Y)}2+
 \langle Q,G'-G\rangle+n^{-100}.
 \tag{A.16}\label{frame:16}
\end{equation*}
Even a failed child has $G'\succeq0$ and $VGV\preceq V\preceq8I$,
so this quantity is at least $(1/2-8\zeta)\mathcal M$. The matrix
$Q$ depends only on the parent. Neither the direction nor the updated
accumulator is needed to compute the price.

\noindent\textbf{Column estimate.}\enspace Let $u=z'_X-c_j$ be the second displacement from
\S\ref{sec:4}. The denominator $a_u=1+\sqrt{1+u^\top
K_j u}$ is computed with the \emph{measured} metric in both columns. With $v_j=K_j u/a_u$ and $\widehat
V=(\widehat G+R_0)^{-1}$, compare
\[
 \underbrace{z=\frac{V R_0u}{a_u}}_{\text{true inverse, for analysis}}
 \qquad\qquad
 \underbrace{\widehat z=\frac{\widehat V R_0u}{a_u}
              =\widehat G^{-1}v_j}_{\text{measured inverse, before rounding}}.
\]
Thus the analytic column keeps the actual displacement and denominator. When $\widehat G=G$, both
columns equal $Uv_j$. The recorded update is a rounding of $\widehat z/B$. Set
\[
 W=zz^\top,\qquad L_D=V(R_0-R_1)V .
\]
Direct multiplication gives
\[
 (D+G^{-1})^{-1}=G V R_0,\qquad
 R_0-R_1\succeq\frac{R_0uu^\top R_0}{1+u^\top R_0u}.
\]
The latter follows by deleting the first endpoint update and reducing $2uu^\top$ to $uu^\top$ before
inversion, then multiplying out the rank-one inverse formula. Inversion reverses positive definite
order by conjugating and diagonalizing. As $R_0/9\preceq K_j\preceq R_0$, this proves
\begin{equation*}
 W\preceq 9L_D,\qquad L_D\preceq V R_0 V\preceq V\preceq8I.
  \tag{A.17}\label{frame:17}
\end{equation*}
In particular $\|z\|<9$. This uses the parallel sum of $G$ and $R_0$ without an eigenspace comparison
for the noisy denominator. The corresponding estimate with $v_j$ built from $R_0$ alone would need a
generally invalid comparison of two rank-one matrices with different ranges.

\noindent\textbf{Settlement.}\enspace At a usable child set $V'=(G'+R_1)^{-1}$ and $E=V'-V$.
Multiplication in the given order yields
\[
 E+V(G'-G)V=L_D+E(G'+R_1)E\succeq L_D+E^2/8 .
\]
Neither inverse commutes in general with the other one. With $X=\xi W-\zeta E$ we have
$\|X\|\le72\xi+8\zeta<1/8$, since $0\preceq V,V'\preceq8I$. Also $(A-B)^2\preceq2A^2+2B^2$ by
positivity of $(A+B)^2$. Therefore
\begin{equation*}
 \begin{aligned}
 X+2X^2 &\preceq (\xi+288\xi^2)W-\zeta E+4\zeta^2 E^2\\
 &\preceq \zeta V(G'-G)V .
 \end{aligned}
  \tag{A.18}\label{frame:18}
\end{equation*}
Indeed $9(\xi+288\xi^2)<\zeta$ and $4\zeta^2<\zeta/8$. Equation \eqref{frame:18} charges the new column as
soon as the prediction data change.

\noindent\textbf{Trace estimate.}\enspace For symmetric $A,\Xi$ of the same size,
\[
 \operatorname{tr} e^{A+\Xi}\le\operatorname{tr}e^A+
 \operatorname{tr}(e^A \Xi)+\tfrac12 e^{\|\Xi\|}\operatorname{tr}(e^A \Xi^2).
\]
Indeed the derivative of the exponential at $B$ in direction $Y$ is $\int_0^1 e^{(1-r)B}Y e^{rB}\,dr$,
by expanding the exponential and integrating powers. Pairing this derivative with $X$ defines a
positive symmetric bilinear form on symmetric matrices. In an eigenbasis of $B$ the coefficient on
entry $ij$ is $\int_0^1 e^{(1-r)b_i+rb_j}dr\le(e^{b_i}+e^{b_j})/2$. Hence the quadratic form at $X$ is
bounded by $\operatorname{tr}(e^B X^2)$.

Along $B=A+t\Xi$ let $g(t)=\operatorname{tr}(e^B \Xi^2)$. By Cauchy--Schwarz for this form,
$|g'|\le\sqrt{g\operatorname{tr}(e^B \Xi^4)}\le\|\Xi\|g$. The second derivative of
$\operatorname{tr}e^B$ is at most $g(t)\le e^{\|\Xi\|}g(0)$ on $[0,1]$. Integrating twice proves the
estimate. Positivity of the same bilinear form proves convexity of
the trace exponential.

\lead{The inverse part}
We have $\|2X\|\le2(72\xi+8\zeta)<1/8$. Apply the estimate with
$\Xi=2X$ and use \eqref{frame:18} to obtain
\[
 \operatorname{tr}\exp(A_e+2X)\le\mathcal M+2\langle Q,G'-G\rangle .
\]
Replacing $W$ in $X$ by $W_b$ gives $X_b=\xi W_b-\zeta E$.
The new exponent is exactly $A_e+X_b+Y$ since $16\chi=\xi$.
Convexity bounds its trace by the average of the traces at
$A_e+2X_b$ and $A_e+2Y$. Thus it is at most \eqref{frame:16} once
the replacement error is covered below.

\lead{The excess time}
Both the truncated time law and its finite implementation satisfy
\[
 \EE s\le3,\qquad
 \EE[(s-16)^2\exp(162\chi |s-16|)]<2^{14}.
\]
Indeed the transform in \S\ref{sec:5.2} at $1/16$ is below two.
For $s\ge0$, $s^2\le 600 e^{s/32}$ by scalar maximization. Use
$(s-16)^2\le s^2+256$, $162\chi<1/1024$ and the negligible
truncation error in the mass. The bounds have slack for the
discretization in \S\ref{sec:7.4}. Since $W_b^2\preceq81W_b$, the
trace estimate at $\Xi=2Y$ gives
\[
 \EE\operatorname{tr}\exp(A_e+2Y)-\mathcal M
 \le 2\chi\operatorname{tr}(P_e W_b)
          (3-16+81\chi\,2^{14})\le0 .
\]
This estimate conditions only on the data before drawing $s$.
In particular it does not require independence from $G'$.

\noindent\textbf{Rounding and test order.}\enspace Record $w$ within $n^{-4000}$ of $\widehat z/B$,
evaluating $v_j$ from the stored data. The displayed
expression for $\widehat z$ follows by the same parallel sum identity with $\widehat G$. When
$\|\widehat G-G\|\le n^{-11000}$ and both inverses are guarded by 8, the error $\|\widehat z-z\|$ is at
most $192n^{-11000}$, since $\|R_0u\|/(1+\sqrt{1+u^\top K_j u})\le3$. This follows from $\widehat
V-V=\widehat V(G-\widehat G)V$. Also $\|\widehat G^{-1}-U\|\le64n^{-11000}$ and $\|v_j\|\le1$. Thus
$\|Bw-z\|<n^{-3900}$ for the trace and $\|w-Uv_j/B\|<n^{-3000}$ for the drift.

Use the recorded sums $S=\sum sww^\top$, $M=\sum(2-s/2)w$.
Replacing $W$ by $W_b$ changes $A_e+2X$ by less than $n^{-3800}$.
On an active parent $\lambda_{\max}(A_e)\le128\lambda$ since
$\chi B^2=512\lambda$. Throughout the replacement the largest
eigenvalue is below $130\lambda$. The derivative of the trace
bounds the resulting error by $d\exp(130\lambda)n^{-3800}<n^{-100}$.

At an auxiliary slot test the lower guard first. The analysis keeps
\eqref{frame:16} on failure and replaces it by the child trace on a pass.
Neither scalar is computed. After a pass stop the copy if $\|S\|\ge1/4$. Before a draw verify $\|Bw\|\le9$ and
$S+T_0ww^\top\preceq I/2$ on stored data. At an accurate active
parent these tests pass by the column estimate, rounding and
$1/4+81T_0/B^2<1/2$. Thus every possible child is in range before
we take expectations. A covariance stop has trace at least
$\exp(128\lambda-8\zeta)>n^{150}$. The initial trace is at most $d$.

\subsection{Pricing and simultaneous amplification}\label{sec:6}

At each active parent use $U=G^{-1}$ and $Q$ from \eqref{frame:16}. For a matrix function $G$, $(\nabla_M
G)^*Q$ has entries $\langle\partial_{M_k}G,Q\rangle$. Define
\begin{equation*}
 \mathcal W=\mathcal L+n^{30}\mathcal E+n^{-20}\mathcal M,\quad
 c^{\rm ideal}=\frac{1}{\eta H_x}U[b_0+n^{30}b_E+n^{-20}(\nabla_M G)^*Q].
  \tag{A.19}\label{frame:19}
\end{equation*}
The price depends only on the settled parent. In particular the derivative of the curvature term uses the
parent matrix $Q$ held fixed. Use a recorded price $c_j$ within $n^{-3000}$ of this expression, as
justified below. Equations \eqref{frame:6}, \eqref{frame:13} and the initial trace give $\mathcal W_0\le30d$.

At a cut, condition on everything through the choice of the recorded direction, including the replies of
every copy. Let $\Delta\mathcal W$ first use the pending trace bound \eqref{frame:16} at the new state. Equations \eqref{frame:14}--\eqref{frame:16} yield
\begin{equation*}
 \mathbb E[\Delta\mathcal W\mid\text{history through the direction}]
 \le -\kappa v_j^\top(X_*-c_j)+n^{-50},\qquad
 \kappa=\frac{\eta H_x}{B}=2^{-36}H/\lambda^2.
  \tag{A.20}\label{frame:20}
\end{equation*}
Indeed the gradient being paired with $w$ is $b_0+n^{30}b_E+n^{-20}(\nabla_M G)^*Q-\eta Gq$. Using
the ideal direction $w=Uv_j/B$ and $q=H_xX_*$ gives the sign and coefficient in \eqref{frame:20}.
Section~\ref{sec:7} bounds the scalar and numerical errors. The excess-time term has nonpositive expected change. The pending value includes the $n^{-100}$ allowance. On a pass \S\ref{sec:5.3} shows the new trace is no greater, and on a
failed test retain the pending value. Acceptance or holding the state changes no term.

\noindent\textbf{Why amplification is valid with arbitrary ties.}\enspace Fix the incoming frame and
one correct bin. Analyze its $k_{\rm rep}$ copies together. In the proof
only, freeze a copy immediately before using data from the first batch whose certified accuracy fails.
If an auxiliary measurement fails after a time draw, keep the unsettled pending value of that child.
All other stops also freeze. The measured guard choices are used on accurate data. Define a process for
each copy using the analytical columns \eqref{frame:9} on recorded arguments.
\begin{equation*}
 Z^{\rm pay}=\mathcal W+
 \kappa\left(\frac1\beta+\frac{\|Y_*\|_F^2}2+
            \sum_{\rm cuts} v_i^\top(X_*-c_i)\right)
 +(T-j)n^{-50},
  \tag{A.21}\label{frame:21}
\end{equation*}
where $j$ counts the time draws of this copy. At both settled and unsettled times it is at least
$\mathcal W+\kappa j/(2\beta)$ by \eqref{frame:8}. At the root it is at most $32d$ since
$\|Y_*\|_F^2/2\le40Cd/H^2$ and \eqref{frame:1} holds. No target-dependent quantity in \eqref{frame:21} is
computed.

\noindent\textbf{Order of conditioning.}\enspace Synchronize copies by iteration slots, padding
inactive copies. The following order specifies exactly
when the payment changes and which inverse is available.

\begin{enumerate}
\setlength{\itemsep}{.25em}
\item \textbf{Before the private draw.}\enspace At the parent \eqref{frame:19} uses $U$ and $Q=\zeta
V P_e V$ from $G,R_0$. Its recorded counterpart uses
$\widehat U,\widehat V$ there. The price is fixed before predicting. Condition now on the full joint
history through both minimizations, all replies, decisions and recorded directions in this slot. In
particular $w$ and $D_+$ are known. Keep the old value of \eqref{frame:21} until the draw. Neither $G'$
nor $V'$ occurs in the price.
\item \textbf{After the draw, before testing the child.}\enspace Each advancing copy uses its own
independent private time. Enter its cut payment and increment $j$,
consuming one $n^{-50}$ reserve. Evaluate $\mathcal L',\mathcal E'$ at the recorded new state and use
$\mathcal M'_{\rm pend}$ in $\mathcal W'$ with the old $Q$. This pending value is nonnegative
even for a child whose inverse will never be used. By \eqref{frame:20} the conditional expectation of each
updated factor in \eqref{frame:21} is at most its previous value. Given the history in step 1 the
objective is fixed, so these unsettled factors are functions of separate fresh coins. Inactive factors
are constant. The conditional expectation of their product therefore factors.
\item \textbf{After the child test.}\enspace At a measurement miss freeze analytically before using
the bad data. At a lower-test failure retain the
pending value and stop. Only on an accurate pass may the trace formed with $V'=(G'+R_1)^{-1}$ replace
the pending value with its allowance, by \S\ref{sec:5.3}. Then test the covariance threshold. Such
settlements, holds, acceptances and freezes can only decrease or preserve each nonnegative factor, even
when the replies depend jointly on several copies.
\end{enumerate}

Induction over the finitely many slots bounds the terminal expected product by the product of the
initial values. The conditioning never includes the future event that all measurements are accurate.
Analytically frozen copies may continue to run in the actual joint history. For deterministic
nonanticipating reply rules a fixed objective and the finite private bit strings suffice to define the
histories. Randomized reply rules can use independent private randomness with measurable transitions,
or one may condition on a fixed realization of that randomness.

In the absence of measurement misses, an unfinished copy either stops for low curvature, stops for the
covariance threshold, or runs out of iterations. The first two have $\mathcal W>n^{28}$ by
\eqref{frame:12} or the trace bound. The last has $j\ge T-N_{\rm acc}\ge T/2$ and hence
\[
 Z^{\rm pay}\ge \frac{\kappa T}{4\beta}\ge 2^{14}D_0^2\ge 2^{14}d .
\]
Thus all copies failing with no misses has probability at most $(32/2^{14})^{16\lambda}\le n^{-100}$ by
Markov's inequality on the product. This replaces sequential repetition. For comparison, independent
randomness in the proposal batches alone would not justify multiplying the success probabilities, since
replies can depend on all the proposals.

The depth balance can also be read off before substituting constants. Acceptances cost $O(\lambda H)$
per solve. The cut cost scale is $O(d B/(\eta H_x)+Cd/H^2)$ by \eqref{frame:8} and \eqref{frame:20}. The
first term is $O(d\lambda^2/H)$ and the second is smaller at \eqref{frame:1}. Balancing gives
$H\asymp\sqrt{d\lambda}$. Only the doubling count adds another factor of $\lambda$.

For the root and timeout inequalities explicitly, $H^2=D_0^2\lambda$, so $\kappa T/(4\beta)\ge
2^{14}D_0^2$. Also $\kappa(1+40Cd/H^2)\le d$ since $H=D_0\sqrt{\lambda}$, $D_0\le 2d$ and
$C/H=1024$. In particular the factor penalty has the required slack.

\subsection{Uniform implementation and error bounds}\label{sec:7}

This section gives one deliberately loose polynomial implementation. Exact Gaussian integrals, the best
law, $q$, the true gap and all exact potentials are proof objects. All sampled results are recorded at
inverse-polynomial precision. The only quantities needed from an oracle are relative values of the
extension. At each physical entry and output check $R^\top R\succeq n^{-4}I$ and $\|x\|+\|R\|_F\le n^3$
by rational elimination and squaring nonnegative sides. The meshes used in the concentration argument
are only for analysis.

\subsubsection{Oracle boundary and the auxiliary batch}\label{sec:7.1}

A value batch includes $f(0)$, subtracted before rounding. For subgradients put $u=\pi p$ and query the
$m_r=n^{100000}$ interior points $t_j u$ with $t_j=(j+1/2)/m_r$, $0\le j<m_r$. Use
\[
 r_p\left(2+\frac1{m_r}\sum_j g_{t_j u}^\top u\right).
\]
All interior subgradients have norm at most one by testing small displacements in both signs. The
slopes of $f(tu)$ are monotone in $t$, between $-1$ and 1. The midpoint choice in each cell lies
between the two extreme one-sided slopes there, as does the average increment slope.

The cell oscillations sum to at most 2 by monotonicity. Thus the absolute error is at most $2r_p/m_r$
for every joint reply rule. If $u$ is approximated, use an inward rounded point and add $r_p$ times the
endpoint error by Lipschitzness. Retained scalar replies can be rounded by bisection on bounded
intervals. The baseline and all rays in a slot are simultaneous.

The following formulas first use ideal extension values. For a specified $y$ draw a smoothing
innovation $Z'$ independent of the variables determining $y$. Use the Hessian observation
\begin{equation*}
 \widehat H(y)=\frac{A}{\sigma^2}e(x+Ry+\sigma Z')\,
 R^\top(Z'Z'^\top-I)R+A\mu R^\top R+\Gamma .
  \tag{A.22}\label{frame:22}
\end{equation*}
Its conditional expectation is $H_f(y)$ by differentiating the physical smoothing density twice.
Importantly, this uses the independent physical noise even for a Hessian evaluated inside another
average. Conditional on $M,S$ the auxiliary batch needs these measurements.

\begin{itemize}
\setlength{\itemsep}{.25em}
\item At each $\tau_i$, draw $Y=\tau_i M+C_{\tau_i}^{1/2}Z$. Use $\widehat H(Y)$, $\widehat H(Y)Y$ and the
tensor with slices $\tau_i(C_{\tau_i}^{-1/2}Z)_k\widehat H(Y)$. Weight these by
$b_i,\gamma_i\tau_i,b_i$, respectively. Their expectations summed over nodes are $G,b_0,\nabla_M G$.
The last identity differentiates the density with respect to its mean. Storing the tensor permits
contraction with the subsequently computed $Q$.
\item Draw a shared outer $V=M+C_1^{1/2}Z$. Define $\tau_0=0$, $d_0'=1$, $d_i'=-l_i$ for $1\le i\le N$. For
each of two probes independently choose $I$ uniformly in $\{0,\ldots,N\}$ and draw fresh inner $Y'$ and
smoothing $Z'$. Form
\[
 W=(N+1)d_I'\,\widehat H(\tau_I V+\sqrt{1-\tau_I^2}\,Y').
\]
Compute the vector
\begin{equation*}
 (C_1^{-1/2}Z)\langle W_1,W_2\rangle .
  \tag{A.23}\label{frame:23}
\end{equation*}
Conditionally on $V$, the two ideal observations are independent with mean $R_f(V)$ for the same fixed
objective. Thus \eqref{frame:23} has expectation $b_E$ by \eqref{frame:14}. All points are chosen before
either reply. Squaring a single noisy probe adds a variance term. Independent outer draws would remove
the conditional square. Sharing the inner noises would also break the factorization.
\end{itemize}

The protection in \eqref{frame:12} uses the exact nonnegative $\mathcal E$. No sampled scalar is assumed
nonnegative. Deterministic errors from rays and rounding are bounded on the full batch below. In
particular the independence argument concerns the ideal observations and requires no independence of
the chosen subgradients.

For a concrete failure of the independent-outer variant, take the one-node illustration
$H_f(v)=1+\tfrac12\sin v$ in one dimension. This is a bounded positive Hessian. Its residual is
$R_f(v)=-\tfrac12 e^{-(1-\rho^2)/2}\sin(\rho v)$. At $M=S=0$ the square of the outer average is zero
and its mean derivative is zero. After a random time the new outer average is proportional to
$e^{s w^2\rho^2/2}\sin(\rho(2-s/2)w)$, up to a nonzero constant.
For $w\ne0$ its square has positive expectation, of order $w^2$ for
small $w$ at fixed cap, although the square and its derivative at
the parent vanish. This is why we integrate the conditional square.

\subsubsection{One ordinary pool for every local gradient}\label{sec:7.2}

At the proposal $(u_c,P_c)$ draw $W,Z'$ and get $e(x+R y+\sigma Z')$ at $y=u_c+P_cW$. For $(u,P)$ in
the local region define
\[
 V=P^{-1}(y-u),\quad
 Q_{\rm loc}=\frac{\det P_c}{\det P}\exp[(\|W\|^2-\|V\|^2)/2].
\]
Weight the extension value by $A Q_{\rm loc}$ for the value and multiply further by
\[
 \big(P^{-1}V,\ \operatorname{sym}(P^{-1}(VV^\top-I))\big)
\]
for the gradient. These are the likelihood ratio and derivatives of the candidate log density at a
fixed $y$. Add the known term $A\mu(\|x+Ru\|^2+\|RP\|_F^2)/2-\log\det P$ and its gradient. The exact
expectations give $J,\nabla J$. Use a separate pool for the current point in the same round.

For a dimension-uniform moment bound put $m=P_c^{-1}(u-u_c)$, $\Sigma=P_c^{-1}P^2P_c^{-1}$. Then
$\|m\|\le16r\sqrt\lambda$ and $\|\Sigma-I\|_F\le32r+256r^2<.032$ by expanding the two factors. In an
eigenbasis with eigenvalues $s_i$, completing each one-dimensional square gives
\[
 \log\mathbb E Q_{\rm loc}^4
 =\sum_i\left[-\frac32\log s_i-\frac12\log(4-3s_i)
                    +\frac{6m_i^2}{4-3s_i}\right].
\]
The log terms together vanish to first order at 1 and are at most $10(s_i-1)^2$ by bounding their
second derivative on this interval. Hence the sum is at most $10(.032)^2+7(16r)^2\lambda<\log n$. This
is where the extra $\sqrt\lambda$ allowed in the mean costs only a fixed polynomial in the batch.

\subsubsection{Explicit finite sampling budgets}\label{sec:7.3}

Use $n^{160000}$ rows per pool or node, with independent rows before deterministic oracle
perturbations. Guard $\|M\|\le n^6$ (automatic with $T<n^4$, $\|w\|\le1$ and $|2-s/2|\le T_0$), $0\preceq
S\preceq I/2$, and the physical and box bounds. The following estimates apply even when the guess of
the optimum value is wrong, provided the proposal passes its guards.

\begin{enumerate}
\setlength{\itemsep}{.25em}
\item Every unweighted ordinary entry and every entire scalar entry of \eqref{frame:22}, its three uses above
and \eqref{frame:23} has fourth norm below $n^{200}$. For instance $\|Y\|$ and $\|V\|$ in the auxiliary
experiment are bounded by $n^6$ plus a sum of at most three Gaussian norms. The extension satisfies
$e(p)\le3(1+\|p\|)$. The score in \eqref{frame:22} costs at most $n^9(1+\|Z'\|^2)$ before the extension.
The product in \eqref{frame:23} costs two such scores, $(2N+2)^2$, a Frobenius pairing and one additional
normal factor. In the ordinary pool use $\|P^{-1}\|\le16$ and the box radii $\le n^2$. These bounds
give the stated margin, for example using $\|\|Z\|\|_{p}\le\sqrt{pd}$ for even $2\le p\le64$ from the
Gaussian moment recursion and the triangle inequality in $L^{p/2}$. By Cauchy--Schwarz a weighted
ordinary entry has second norm at most $n^{201}$.
\item Set whole summands to zero, keeping the fixed denominator, for rows outside the coordinate window
$[-n,n]$ and clip the ordinary log ratio to $[-48000\log n,48000\log n]$ before exponentiating. The
window bias is below $n^{-30000}$ by Cauchy--Schwarz and the Gaussian tail. Above the upper cutoff the
bias is at most $n^{201}(n/n^{192000})^{1/2}$ by the fourth moment and Markov. Raising the tiny ratios
to the lower cutoff costs $\le n^{200-48000}$. These bounds also cover single-point comparison pools.
\item On this window all clipped scalar entries, and their Lipschitz bounds in the local candidate and in the
sampled coordinates inside the window, are below $n^{48300}$. Indeed the normal norms are $\le n^2$,
the extension is 5-Lipschitz, and derivatives of the ordinary log ratio use $P^{-1}$ and at most
quadratic polynomials in $V$. The exponential after clipping is $n^{48000}$-Lipschitz. Use Frobenius
error $n^{-300000}$ for the ramp and for the roots and inverse roots of $C_t$ on $[1/2,1]$ by
\S\ref{sec:7.5}. Matrix and vector sums here have fewer than $n^{10}$ terms per row. The bound includes
perturbations of a relative extension value and of the known correction.
\item For a bounded variable in $[-K,K]$ the average of $m$ independent copies has deviation $t$ with
probability at most $2e^{-mt^2/(2K^2)}$. Indeed the log moment generating function of the centered
variable has second derivative equal to a tilted variance, bounded by $K^2$. Integrate twice, use
independence and optimize exponential Markov in both signs. Use $K=n^{48300}$ and $t=n^{-12000}$. For
the ordinary pool apply the bound on a theoretical mesh of spacing $n^{-80000}$ of the feasible region.
Its log size is $O(d^2\log n)$ by subdividing a containing cube into cells of diameter at most this
spacing and taking one point per occupied cell. Interpolate the clipped expectations and the sample
sums by the same Lipschitz bound. This union bound covers every adaptive local iterate. Auxiliary data
require only a union over the polynomial number of entries. No mesh is constructed.
\item For finite coins use a grid of mesh $\Delta\le n^{-300000}$ within a factor two of that value. On
$[-n,n]$ put masses proportional to midpoint normal densities. Round the cumulative probabilities to a
dyadic grid of step at most $\Delta^3$ and use a fixed-length uniform bit string. The law of cells
differs from the rounded continuous normal by $O(\Delta)$ in total variation, including the tail, since
the integral of the absolute density derivative is bounded. Compute each unnormalized mass as cell
width times midpoint density (up to a common normalizing constant) to absolute error $\Delta^3$ before
normalization and use nonnegative rounded masses. The grid has polynomial size. The same discrete
approximation works for the uniform index in \eqref{frame:23}. Couple all draws to the ideal cells,
charging the total failure probability by a union bound. On matching cells, the Lipschitz estimates
give negligible error. Use inward endpoint and reply precision $n^{-300000}$ and the ray count of
\S\ref{sec:7.1}. On the window each $r_p\le n^{30}$, so even after the maximal clipped weight and the
two factors in \eqref{frame:23} the deterministic error is below $n^{-30000}$. Each ideal probe can be
perturbed with knowledge of all the other probes. The bound is pathwise.
\item The number of guesses (bins) is below $n^{541}$. Including repetitions, slots, coordinates, nodes and
all solves, there are fewer than $n^{600}$ pools and fewer than $n^{161000}$ scalar random coordinates
before ray expansion. Conditional on any past the fresh ideal pools obey the same bounds. Combining the
preceding estimates yields total failure probability below $n^{-1000}$ for the sampling tolerances.
Equivalently one can union bound first misses at guarded requests. We can use joint errors $n^{-11000}$
for $G,b_0,b_E,\nabla_M G$ and ordinary values and gradients, including summation and evaluation errors
by using guard digits. Each oracle row costs at most two extension endpoints plus any shared baseline
or the midpoint rays. Even counting \emph{all rounds together}, $n^{270000}$ bounds the number of
queries in this direct Euclidean algorithm. The value implementation with
errors at most $n^{-300000}$ per relative value obeys the same row bound,
since $2n^{30+48300-300000}<n^{-30000}$ with room for the other perturbations.
Section~\ref{sec:high} counts calls on $K$ by composing the value
implementation with either values or one random midpoint per occurrence.
\end{enumerate}

All bounds are for fixed exponents. The sampling proof involves no factor of the dimension of a
polynomial space of degree $N$.

\subsubsection{Finite guards, prices and time sampling}\label{sec:7.4}

At each visited state retain the symmetrized rational measurement $\widehat G$. Abort the copy if
$\|\widehat G\|_F\ge n^{100}$. On accurate data the bound follows from \eqref{frame:11} and $\|H_f\|_F\le
n^9$. Before inversion, approximate $\lambda_{\min}(\widehat G)$ to absolute error at most $1/64$ by
bisection and pass if the result is at least $1/4$. Use the other $1/64$ of the allowance for
measurement. Indeed the Rayleigh minimum changes by at most $\|\widehat G-G\|\le n^{-11000}<1/64$ on
accurate data. The total error against $\lambda_{\min}(G)$ is at most $1/32$. By \eqref{frame:12} a
failure forces $\sqrt{\mathcal E}>7/32$, while a pass gives $\lambda_{\min}(G)\ge7/32$ and
$\lambda_{\min}(\widehat G)\ge15/64$. Also check $\widehat G\succeq I/8$ exactly before use.

For bisection start from $[-n^{100},n^{100}]$ and use positive semidefiniteness after a scalar shift.
For exact PSD tests one can eliminate a positive diagonal pivot by a Schur complement, rejecting a
negative diagonal or a nonzero entry in a zero diagonal row. Check exact $S\prec I/4$ before continuing
and the proposal bounds of \S\ref{sec:5.3} before sampling. Check $\|M\|\le n^6$ at visits. It follows
already from $T<n^4$, $\|w\|\le1$ and the time cap.

For $U$ and $V$ the inverse difference identity gives measurement errors below $128n^{-11000}$ at
active parents. Compute $Q$ by replacing $G$ in \eqref{frame:16} by $\widehat G$ everywhere. The exact and
recorded exponential arguments have top eigenvalue at most $128\lambda$ at active parents, bottom
eigenvalue at least $-8\zeta$. The same holds on their connecting segment. The exponential derivative
in \S\ref{sec:5.3} bounds the error amplification in Frobenius norm by $\exp(128\lambda)$. This leaves
joint error below $n^{-10000}$ in $Q$ and $\|Q\|_F<n^{470}$. A stopped large trace need never be
computed. The analytic bounds on $H_f,\psi$ and Gaussian moments give $\|b_0\|,\|b_E\|,\|\nabla_M
G\|_F\le n^{100}$.

The price \eqref{frame:19} has norm below $n^{1000}$ and can be recorded to norm error at most $n^{-3000}$
since $\eta^{-1}<n$, $H_x\ge1$. Abort on a recorded price of norm exceeding $n^{1500}$. Use the
recorded $\widehat G$ itself in the two prediction problems. There is no need for the prediction to be
continuous in the empirical price or metric. The recorded direction $w$ uses the precision of
\S\ref{sec:5.3}. Keep exact dyadic sums for $S,M$.

\lead{Sampling a time with finite bits}
Discard $s<n^{-1}$, of mass below $n^{-20000}$ by the factor
$e^{-2/s}$ in $p$ (substitute $1/s$). On $[n^{-1},T_0]$ use
midpoints of cells of length $n^{-10000}$. The density, omitting a
common constant, is $s^{-5/2}\exp(-2/s-s/8)$, with derivative bounded
by $n^6$. The total variation error of the cell probabilities is below
$n^{-9000}$ by summing the midpoint errors over length $T_0<n$.
The normalizing integral is bounded below by an absolute constant,
as seen on $[1,2]$. Use nonnegative masses computed to absolute
error $n^{-30000}$ and round their normalized cumulative sums
monotonically to a dyadic mesh $n^{-30000}$. There are fewer than
$n^{10002}$ cells. This uses a fixed number of private bits per
draw. Taylor evaluation and bisection suffice for these masses by
\S\ref{sec:7.5}. In particular the two moment tests for the excess
time are unaffected since their sizes and first derivative bounds
on this interval are below $n^{100}$.

The linear combination of Gaussian averages used in
\eqref{frame:20} and its derivative along \eqref{frame:time}
are bounded by $n^{900}$. For the derivative, the mean has speed
at most $\|w\|/2$ and the covariance derivative is $-t^2ww^\top$.
Differentiating the normal density produces a linear score and a
centered quadratic score, of combined second norm at most ten since
the covariance is at least $I/2$. Apply the same growth bounds as
after \eqref{frame:15}. Thus time discretization costs less than
$n^{-3000}$ in the drift. The price and direction errors cost less
than $n^{900-3000}$ by \eqref{frame:14}--\eqref{frame:16}. Together
with the error of \eqref{frame:15} and the $n^{-100}$ allowance
these fit $n^{-50}$ on each actual history.

\subsubsection{Polynomial convex minimizations}\label{sec:7.5}

For clarity we describe how to implement all solves to any of the specified inverse-polynomial
tolerances. No convergence claim relies on a small change between successive iterates.

\noindent\textbf{Base projection.}\enspace Both $\mathcal D$ and $K_0$ are products of a mean ball
and a spectral interval intersected with a
Frobenius ball. Their diameters are below $n^4$, and $(0,I)$ and $\mathsf L^{-1}(0,I)$ are centers of
interior balls of radii $1/4$ and $1/(4H)$, respectively. In particular the mean radius in the
normalized box is $1280d/H$, and $C$ is greater than one by a fixed margin. Project the mean radially.
For a symmetric input $Y$ the factor projection is obtained by clipping the eigenvalues of $\alpha Y$
to the prescribed interval, with $\alpha=1$ unless the Frobenius bound is violated. In the latter case
decrease $\alpha$ to achieve equality. Indeed for a squared ball multiplier $t\ge0$ the penalized
squared distance reduces to projection of $Y/(1+t)$ on the interval. In a diagonalizing basis,
off-diagonal entries only increase the squared distance and diagonal entries must lie in the interval.
Complementary equality for the ball then proves optimality. The clipped norm is continuous and
nondecreasing in $\alpha\in[0,1]$ since the floor is positive. The matrix is $\|Y\|_F$-Lipschitz there.

Exact eigenvectors are unnecessary. On $[-K,K]$ a scalar Lipschitz function has a degree-$j$ Bernstein
approximant with uniform error $\le K\,\mathrm{Lip}/\sqrt j$. After rescaling, the polynomial at
$x\in[0,1]$ is the expectation of the function at a binomial proportion of mean $x$ and variance
$\le1/(4j)$. The spectral theorem passes the bound to operator norm, with $\sqrt d$ loss in Frobenius
norm. Evaluate the polynomial by rational arithmetic on rounded rational arguments. On $[0,1]$ the
Bernstein basis weights are nonnegative and sum to one, so rounding the scalar coefficients uniformly
costs at most their maximal error in operator norm. One may use the recursion of successive convex
interpolation on the commuting polynomials in the scaled matrix, with exact rational intermediates and
final rounding. This implements clipping and the ramp, as well as square roots and inverse roots on
intervals separated from zero.

Bisection in $\alpha$ with accurate norm tests suffices. At an ambiguous test the computed radius is
within a prescribed tolerance of the bound. If $P_1,P_2$ are exact clipped factors at ordered
parameters, their ordered nonnegative eigenvalues give $\|P_1-P_2\|_F^2\le|\|P_1\|_F^2-\|P_2\|_F^2|$.
This controls the distance even on flat intervals, including the test at $\alpha=1$. Otherwise shrink
the parameter interval using its Lipschitz bound. To ensure feasibility, if the approximate point is
within $e$ of a feasible point, mix toward the fixed interior center of inradius $s_0$ by $2e/s_0$ for
$e<s_0/4$. The mixed point has room for another $e$ of rounding by convexity. The total displacement from the feasible point is at most $2e+2eD_b/s_0$ for base diameter $D_b$. This gives arbitrarily accurate feasible base projections with polynomial effort.

\noindent\textbf{Projected steps.}\enspace On a compact convex set of diameter $\le D_b$ for an
objective with reported gradient norms $\le M_b$,
take $m$ projected steps of length $\alpha=D_b/(M_b\sqrt m)$ and average the pre-step points. Use upper
bounds at least one. If gradient errors are at most $e_g$, subgradient inequalities have additional
additive error $e_s$, and feasible projections are within $e_p$ of exact, the gap is at most
\[
 D_b M_b/\sqrt m+D_b e_g+e_s+(2D_b e_p+e_p^2)/(2\alpha).
\]
Indeed expand squared distance to a minimizer, use the projection inequality and add the stated
distance perturbation. Telescope and apply convexity. To achieve gap $\delta$ take the next square
$m\ge(10D_bM_b/\delta)^2$, and each remaining term $\le\delta/10$. In the ordinary optimization apply
this to the \emph{true} $J$ with the uniformly accurate field. The clipped sample estimates need not
themselves be gradients of a convex function.

\noindent\textbf{Further constraints.}\enspace Suppose convex inequalities $h_i(z)\le0$ on the base
have a common point of slack $s_0>0$, which need
not be known. For $0<\delta\le1$ set $\zeta=\min(s_0/4,\delta s_0/(20D_bM_b))$ using the unpenalized
bound. Minimize on the base
\[
 F_b(z)+\frac{4(D_bM_b+1)}{\zeta}\max(0,\max_i h_i(z)+2\zeta)
\]
to gap $\delta/4$ with the enlarged subgradient bound. A comparator formed by mixing the constrained
optimum by $2\zeta/s_0$ toward the slack point incurs no penalty and increases the original objective
by $\le\delta/10$. Since the original objective range is $\le D_bM_b$, the positive tightened violation
is $\le\zeta/4$. This gives true feasibility, rounding slack and original gap below $\delta$.

Extend the negative log of a new cut below 1 by its tangent at 1. All other nonlinear terms have the
bounds of \S\ref{sec:4}. On the base every required bound is polynomial, including the coefficients of
\eqref{frame:7}. For example, $n^{100}$ bounds the unpenalized subgradient norms of the prediction
problems by \eqref{frame:9}, the cut slope bounds and $T<n^4$. The terms containing old prices are
constant in the optimization variables. A bound $n^{50}$ suffices for ordinary true gradients, the
gradients of squared distances at the projection inputs and the coefficients of the additional
constraints. For an ordinary projected step the input lies within $D_b$ of the last feasible point
because the step length times the gradient bound is $D_b/\sqrt m$.

A near-maximizing constraint gives a subgradient with additive error its deficit. For a norm within a
tiny tolerance of zero one may use zero with additive error at most that tolerance. Exact rational
branch tests suffice for the slack quadratics. Compute gradients from \eqref{frame:9} to the necessary
tolerance. After averaging, any final dyadic rounding can be preceded by a sufficiently small mix
toward the interior base center, spending less than half of the remaining additional slack and
objective allowance. One can reduce the requested gap by a factor of two first.

Use the last procedure for the prediction problems (common slack 1), and for the squared-distance
projection in \eqref{frame:7} (slack $n^{-400}/3$). Squared distance divided by two is 1-strongly convex,
so objective error $e_p^2/2$ gives distance $e_p$.

For ordinary optimization, \emph{project each step onto the base intersected with the local ball} by
using the penalty procedure only on the squared-distance objective, with the additional constraint
$\|z-y\|_{\rm loc}-r\le0$ and slack $r$ at $y$. This inner computation uses known distances. Start the
outer steps at $y$. All empirical field calls are then within the proved region. The nesting has depth
one. For example take $D_b=n^4,M_b=n^{50},m=100 n^{2508},e_p=n^{-2600}$ for the ordinary outer steps.
Then $\alpha=n^{-1300}/10$. The available $n^{-2000}$ ordinary errors suffice for gap $n^{-1200}$
because the actual diameter is $\le D_b=n^4$. Indeed the optimization term is $n^{-1200}/10$, the field
term is at most $n^{-1996}$ and the projection term at most $15n^{-1296}$. Smaller tolerances required
in the prediction problems involve only stored data, with no further oracle sampling.

\noindent\textbf{Arithmetic conventions and caps.}\enspace Rationals may be retained for predictions,
constraints, prices and frame updates after the indicated
rounding. The frame products across $4\lambda$ updates have polynomial length with common dyadic
denominators. The sums defining $D,t_i$ use recorded endpoints, and the formula for each $v_i$ can be
stored with its rational input and one square root, avoiding a growing nest of radicals. Inverses of
guarded rational matrices can be computed by elimination. Determinants and minors have polynomial bit
lengths by the product expansion after clearing denominators. The interpolation coefficients can use
the factorial formula or its ratio recursion.

For exponential evaluation on arguments of magnitude $K$ use Taylor truncation with, for instance,
$\lceil100(K+\log(1/e)+1)\rceil$ terms for error $e<1$, by the factorial remainder. The same bound
holds for symmetric matrices of norm $\le K$. Compute logarithms by power-of-two scaling and the series
$2\sum_{j\ge0}t^{2j+1}/(2j+1)$ with $t=(x-1)/(x+1)$ on $1\le x\le2$. No unbounded likelihood is
exponentiated.

All the ranges and inverse error targets here are polynomial in $n$, or require only polynomially many
digits in $n$ for intermediate polynomial evaluations. For example, rational powers in one Bernstein or
Taylor evaluation have degree polynomial in $n$, and can be formed exactly on rounded rational
arguments before final rounding. Sum rounded entries using common denominators or retain guard digits
for the number of terms. Projection and optimization iterations re-round with the indicated feasible
error at each step. These rules use polynomial sequential arithmetic, including the finite grids for
scalar sampling. They make no precision-length claim for the unbounded raw value offset.

Apply the same loop limits on every branch using the a priori bounds. Reject a copy before inversion if
a required test fails, before using an out-of-range price, or on infeasible numerical outputs. Check
feasibility of recorded constraints on rational data. Correct guesses with accurate inputs satisfy the
error margins proved above. On other guesses the program need not determine whether a hidden feasible
point exists. It runs the bounded procedure, discards invalid outputs and never queries outside the
allowed domain. These checks also bound work on erroneous samples.

\subsubsection{A polynomial bound for the internal arithmetic}\label{sec:work}
We give a loose count to make the composition in \S\ref{sec:high}
quantitative. Count scalar rational operations, comparisons and random
bits. Bounded scalar approximations are implemented as above.
A cap of $n^{3000000}$ suffices for the direct frame procedure.
The following estimates explain the large exponent.

\lead{Optimization}
In all the penalty solves one may use $\delta=n^{-22000}$,
$D_b=n^4$, unpenalized $M_b=n^{100}$ and common slack at least
$n^{-401}$. This $\delta$ suffices even for the prediction accuracy
$n^{-21000}$ and the inner squared-distance projections.
Then $\zeta\ge n^{-22510}$ in the penalty formula, the coefficient
is at most $n^{22616}$ and $n^{23000}$ bounds the enlarged subgradients
since each added constraint has slope at most $n^{50}$.
Use $n^{91000}$ inner steps, with step length $n^{-68496}$, feasible
projection error $n^{-100000}$ and field and supporting-inequality
errors at most $n^{-30000}$. In the projected bound the first term
is $n^{-22496}$ and the projection term is below $2n^{-31499}$.
The sum is less than $\delta/4$. Accuracy $n^{-60000}$ before the
penalty multiplier suffices for constraint comparisons and slopes.
For the norm constraint use the zero slope within this tolerance of
zero, and otherwise divide using absolute input accuracy $n^{-300000}$.
All other tests use rational branches or the smooth formulas above.

\lead{Counting the loops}
Projection inputs have norm at most $n^6$, since each step moves by
at most the base diameter. For the spectral bisections use absolute
accuracy $n^{-300100}$ for function values and parameter intervals.
The squared-norm comparison and the interior mixing argument in
\S\ref{sec:7.5} then give projection error below $n^{-100000}$,
even with inradius $n^{-5}$. For clipping, the ramp and the two
root functions, interval radii and Lipschitz constants are at most
$n^6$. Degree $n^{700000}$ suffices by the Bernstein estimate.
Even the quadratic recursion for polynomial evaluation, including
matrix products, coefficient rounding and bisection, takes fewer than
$n^{1500000}$ scalar operations per projection or matrix function.
Here there are fewer than $n^{10}$ bisection steps, using dyadic
precision for scalar coefficients. The logarithm and exponential
series and the time sampler also fit this bound. In particular
normal density arguments on the window are bounded by $n^2$.

There are fewer than $n^{600}$ pools, and one may charge each such
slot $n^{2510}$ outer steps, each with $n^{91000}$ inner steps.
Even scanning $n^{160000}$ rows at every step and allowing $n^{100}$
further scalar or matrix evaluations per row covers all coordinates,
stored cuts and nodes. The normal grid has fewer than $n^{300002}$
cells and can be built once, with cumulative masses sampled by binary
search. Even scanning the grid for each of $n^{161000}$ scalar draws
fits $n^{500000}$ evaluations in total. The direct rays fit this
count as well. Multiplication by the preceding per-evaluation bound
proves the advertised cap with slack. The rational length argument in
\S\ref{sec:7.5} gives polynomial bit costs for the internal computations.

\subsection{Depth and accuracy of the Gaussian algorithm}\label{sec:8}

At the end of each solve compare \emph{all} feasible candidates by fresh ordinary value pools centered
at the candidates. This includes candidates from wrong guesses. If a correct-bin repetition has
finished and the comparisons are accurate, the selected point has gap below
$n^{-350}+2n^{-2000}<n^{-100}$ from $J_*$. Thus the entry induction continues. From \eqref{frame:21} and
the sampling bounds, a first failure across $4\lambda$ solves has probability at most $4\lambda
n^{-100}+n^{-1000}<n^{-80}$. This uses the bound conditionally at every entering frame, with no union
over hypothetical histories.

Each iteration costs at most two oracle rounds across all bins and repetitions. Allow two extra slots
for terminal settlement and comparison. The cap is
\[
 4\lambda(2T+2)=O(\sqrt d\,\lambda^{5/2})=O(\sqrt d\,L^{5/2}).
\]
Section~\ref{sec:7} gives one fixed polynomial in $2d/\varepsilon$ for queries and another for work.
The $\varepsilon$ exponent is independent of all interpolation degrees and dimensions. The costs
include initialization and final selection.

On the accurate path, at $A=n$ compare the last law to the halfway interpolation between it and a point
mass at a true ball minimizer $x_*$. The new factor is $R/2$ and the mean is $(x+x_*)/2$. Convexity and
the entropy loss $d\log2$ give
\[
 \mathbb E h(x+RW)-h(x_*)\le 2(g_{\rm out}+d\log2)/n .
\]
By Jensen, the extension bound and the quadratic at $x_*$,
\[
 f(\pi x)-f_*\le[2(.08+\log2)d+5\sqrt d+1/2]/n.
\]
Use an inward rounded projection within $n^{-3}$, keeping the gap below $\varepsilon/2$. The gap is at
most 2 on every fallback or erroneous run. Thus the probability and expectation claims both hold. This
completes the proof of the Euclidean frame theorem.

\clearpage
\section{Symmetric position and the projection estimate}\label{app:geometry}

This appendix proves the simultaneous covering lemma used in
Lemma~\ref{lem:proj}. The symmetric $MM^*$ estimate belongs to the
theory of Figiel and Tomczak-Jaegermann~\cite{FTJ}, Lewis~\cite{Lewis}
and Pisier~\cite{Pisier}. See also Aubrun and Szarek~\cite[Chapter 7]{AS}. The iteration yields the form
of Milman's $M$-ellipsoid theorem~\cite{Mil,Bobkov} used here. Compare
the construction in Dadush and Vempala~\cite{DV}. We supply the
arguments with constants to make clear that only symmetric bodies
enter the position estimate. Symmetry here means symmetry about zero.
All these positions are existential. The isotropic estimates of
Bizeul and Klartag~\cite{BK} and Bizeul~\cite[Theorem 1.1 and
Corollary 1.5]{Biz} concern a different position. We do not invoke
a nonsymmetric $MM^*$ estimate.

\subsection{A symmetric estimate in terms of the current distortion}\label{sec:mm}

For a symmetric convex body $C$ suppose an invertible image $C_0$ satisfies $B_d\subset
C_0\subset \Delta B_d$. There is a linear image $A$ of $C$ for which, writing $G$ for standard
Gaussian and $M$ for the smallest positive odd integer at least $\log_2\Delta$,
\begin{equation*}
 \mathbb E\gamma_A(G)\ \mathbb E h_A(G)\ \le 4 M d.
 \tag{B.1}\label{geo:1}
\end{equation*}
The parameter is the current distortion $\Delta$, essential for iteration. The usual
$O(d\log(2d))$ follows by taking a basis of maximum absolute determinant in $C$. Its coordinates
give $B_1^d\subset C_0'\subset B_\infty^d$ by symmetry and determinant replacement, hence
distortion at most $d$ after scaling. Here $B_1^d,B_\infty^d$ are the unit balls of the indicated
norms.

Minimize $\mathbb E\gamma_{C_0}(T G)$ over determinant-one $T$. This is continuous and tends to
infinity with $\|T\|$ since $\mathbb E\|TG\|\ge\sqrt{2/\pi}\|T\|$ by testing a top left singular
vector, and $\gamma_{C_0}(x)\ge\|x\|_2/\Delta$. A minimizer exists. Write $A=T^{-1}C_0$ and
$\lambda=\mathbb E\gamma_A(G)$. Choose the maximizing vectors
\[
 u(x)\in\operatorname*{arg\,max}_{v\in A^\circ}\langle v,x\rangle,\qquad
 v(x)\in\operatorname*{arg\,max}_{y\in A}\langle y,x\rangle .
\]
Almost everywhere each maximizer is unique and is the gradient of its support function. Indeed on
lines parallel to each coordinate axis the two one-sided derivatives agree almost everywhere by
monotonicity. Fubini gives agreement in every coordinate almost everywhere, pinning down every
coordinate of a maximizer. Uniqueness and compactness give differentiability by comparing the two
maximizing points at nearby arguments. Define the fields by coordinate derivatives on the
differentiability sets and as zero elsewhere. Limits of difference quotients give measurability.
Differentiating along $T\exp(tH)$ for arbitrary traceless $H$, dominated by a constant times
$\|G\|$ locally, yields
\begin{equation*}
 \mathbb E[u(G)G^\top]=(\lambda/d) I.
 \tag{B.2}\label{geo:2}
\end{equation*}
The pairing with every traceless matrix vanishes and the trace is $\lambda$.

For independent $G,G'$ and $|t|<1$ consider the scalar
\[
 p(t)=\mathbb E\langle u(tG+\sqrt{1-t^2}G'),v(G)\rangle .
\]
It has absolute value at most one by symmetry and polarity. The degree decomposition of the
Gaussian averaging operator proved in \S\ref{sec:5.1} gives $p(t)=\sum_{j\ge0}p_j t^j$. In the
scalar product replace the two fields by $T^{-\top}u$ and $T v$, taking values in $C_0^\circ$ and
$C_0$ almost everywhere. Their Euclidean lengths are at most 1 and $\Delta$. Summing the absolute
degree pairings and using Cauchy--Schwarz and Parseval gives $\sum |p_j|\le\Delta$. The linear
coefficients of the first field in the original pairing are \eqref{geo:2}, so
\[
 p_1=\lambda\,\mathbb E\langle G,v(G)\rangle/d=\lambda\,\mathbb E h_A(G)/d .
\]
This is where the two fields must be transformed in dual coordinates.

Truncate to degree $M$ to get $P_M$. On $[-1/2,1/2]$ the discarded tail is at most $\Delta
2^{-M-1}\le1/2$. For every polynomial $R$ of degree at most this odd $M$,
$|R'(0)|\le M\max_{[-1,1]}|R|$. To verify it interpolate at $x_j=\cos(j\pi/M)$, $0\le j\le M$.
The node polynomial $W(x)=\prod(x-x_j)$ is even and $W(0)\ne0$. The derivatives of the
interpolation basis at zero are $-W(0)/(x_j^2 W'(x_j))$ and alternate in sign. Their absolute sum
equals $|T_M'(0)|=M$ by applying them to the alternating values of $T_M(\cos u)=\cos(Mu)$, a
polynomial by the cosine recurrence. Apply this to $P_M(x/2)$, of supremum at most two. Then
$|p_1|\le4M$, proving \eqref{geo:1}.

\subsection{Two estimates for truncation}\label{sec:truncation}

\lead{Gaussian packing (Sudakov minoration)} If $w(C)=\mathbb E h_C(G)$, then
\begin{equation*}
 \log N(C,R B_d)\le 128 w(C)^2/R^2.
 \tag{B.3}\label{geo:3}
\end{equation*}
Take a maximal $R$-separated set of size $n$, which gives a cover. For $n\ge2$ the Gaussian
variables $X_i=\langle G,x_i\rangle$ have pairwise squared increment distances at least $R^2$,
those of $Y_i=R Z_i/\sqrt2$ for independent standard normals $Z_i$. Thus $\mathbb E\max
X_i\ge\mathbb E\max Y_i$ by the Sudakov--Fernique comparison
(see~\cite[Theorems 10.18 and 11.12]{Tropp}). To verify the comparison, use independent vectors $X,Y$ and
the smooth maximum $f(x)=\beta^{-1}\log\sum_i e^{\beta x_i}$. Its Hessian is
$\beta(\operatorname{diag}p-pp^\top)$ with the exponential weights $p_i$. Differentiating
$\mathbb E f(\sqrt t X+\sqrt{1-t}Y)$ and integrating each Gaussian by parts gives
\[
 \frac{\beta}{4}\sum_{i,j}\mathbb E[p_i p_j]
 \big(\mathbb E(X_i-X_j)^2-\mathbb E(Y_i-Y_j)^2\big)\ge0 .
\]
Pass to the endpoints by continuity and let $\beta\to\infty$, with approximation error at most $\log(n)/\beta$.

For $\log n\le16$, $\mathbb E\max Z_i\ge\mathbb E\max(Z_1,Z_2)=1/\sqrt\pi\ge\sqrt{\log n}/8$.
Otherwise put $u=\sqrt{\log n}/2$. Integrating over $[u,u+1]$ gives $\Pr(Z_1\ge u)\ge
n^{-9/32}/3$ because $u+1\le3\sqrt{\log n}/4$. The maximum exceeds $u$ with probability at least
$.99$ and its negative part has mean at most one. Thus the same lower estimate holds. Squaring
$w(C)\ge R\sqrt{\log n}/(8\sqrt2)$ proves \eqref{geo:3}.

\lead{Volume of a truncated sum} For symmetric convex bodies $C,U,Z$,
\begin{equation*}
 |C+Z|\le N(C,U)\, |(C\cap U)+Z|.
 \tag{B.4}\label{geo:4}
\end{equation*}
Indeed cover $C$ by translates $y+U$. For a nonempty piece let $W=(C\cap(y+U))+Z$. Then
$(W-W)/2\subset(C\cap U)+Z$ by convexity and symmetry, and $|(W-W)/2|\ge|W|$. Sum the bounds over
the cover.

For completeness the latter inequality follows from $|(A+B)/2|\ge\sqrt{|A||B|}$ for convex
bodies. This follows by induction from the interval inequality. Slice perpendicularly to one axis
with slice volumes $a(x),b(y)$. For $0<t<1$ let $x(t),y(t)$ be the respective $t$-quantiles for
uniform volume. They have derivatives $|A|/a(x)$ and $|B|/b(y)$ in the interiors. The slice
volumes are positive and continuous there, for example by interpolating each interior slice
toward fixed points on either side to bound adjacent slices in both directions. At
$(x(t)+y(t))/2$ the induction hypothesis gives slice volume at least $\sqrt{a(x)b(y)}$. The
change of variable contributes $(|A|/a(x)+|B|/b(y))/2$. Their product is at least
$\sqrt{|A||B|}$, and integration proves the claim. Degenerate pieces of zero volume are
immaterial.

\subsection{The two coverings in the same coordinates}\label{sec:covers}

\begin{coverbound}
For every origin-symmetric convex body $S$ one can choose an ellipsoid $E$ centered at zero so that
\begin{equation*}
 N(S,E)\le 2^{70d},\qquad N(S^\circ,E^\circ)\le 2^{70d}.
 \tag{B.5}\label{geo:5}
\end{equation*}
Sending $E$ to $B_d$ produces the single transformation in Lemma~\ref{lem:proj}, with its inverse
transpose on the polar.

\end{coverbound}
\begin{proof}
Start at $C=S$ with the distortion budget $\Delta=d$ from \S\ref{sec:mm}. Stop whenever
$\Delta\le2^{64}$. Otherwise put $l=\log_2\Delta>64$, and use \eqref{geo:1} to put $C$
temporarily in coordinates in which
\[
 w(C)w(C^\circ)\le 8 l d .
\]
Define $R=l w(C)/\sqrt d$ and $1/r=l w(C^\circ)/\sqrt d$. We have
\[
 1\le l^2/2\le R/r\le 8 l^3.
\]
For the lower estimate $\gamma_C(x)h_C(x)\ge\|x\|_2^2$ and Cauchy--Schwarz give
$w(C)w(C^\circ)\ge(\mathbb E\|G\|_2)^2\ge 2d/\pi$, the last bound from $\|G\|_2\ge\|G\|_1/\sqrt
d$.

Replace $C$ by $C_+=\operatorname{conv}((C\cap R B_d)\cup r B_d)$ and undo the temporary
coordinate change. In those coordinates $C_+$ contains $C\cap R B_d$ and $C_+^\circ$ contains
$C^\circ\cap r^{-1}B_d$. The latter follows by testing both parts of the convex hull. Equations
\eqref{geo:3}--\eqref{geo:4} imply for \emph{every} symmetric $Z$, in the original coordinates as
well,
\[
 |C+Z|\le \exp(128d/l^2)|C_++Z|,\qquad
 |C^\circ+Z|\le\exp(128d/l^2)|C_+^\circ+Z|.
\]
For the second inequality the comparison maps back by the inverse transpose. Crucially the
estimates apply with the eventual ellipsoid fixed in hindsight.

The new distortion budget can be $8l^3$, since $rB_d\subset C_+\subset R B_d$ in the temporary
chart. Its binary logarithm is at most $l/2$ for $l\ge64$, by checking 64 and differentiating.
Thus the procedure terminates. Read the costs backwards to see that $\sum
128/l^2\le128(1-1/4)^{-1}/64^2=1/24$. At the end some $E$ satisfies $E\subset C_{\rm end}\subset
2^{64}E$. Iteration now gives
\[
 |S+E|\le e^{d/24}(2^{64}+1)^d|E|,\qquad
 |S^\circ+E^\circ|\le e^{d/24}2^d |E^\circ|.
\]
Maximal packings by half-sized translates give $N(S,E)\le 2^d|S+E|/|E|$ and the polar
counterpart. Both are smaller than $2^{70d}$. \end{proof}

\paragraph{Author contributions and use of AI.}
Qian Peng and Peiwei Wu conceived the research program, formulated the cross-domain mathematical transfers and proof strategy, reviewed the manuscript, and take full responsibility for its content. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, Lean~4 formalization, and manuscript preparation and editing.

\clearpage
\phantomsection

\end{document}